\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx,placeins,enumitem,needspace}
\usepackage[margin=1in]{geometry}
\setlist{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,positioning,calc}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={The Unrestricted Telescope Conjecture Is False in Dimension Two and Beyond},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheoremstyle{breakoq}{6pt}{6pt}{\itshape}{}{\bfseries}{.}{\newline}{}
\theoremstyle{breakoq}
\newtheorem{openquestion}{Open Question}[section]
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\allowdisplaybreaks
\DeclareMathOperator{\Perf}{Perf}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\Loc}{Loc}
\DeclareMathOperator{\Qcoh}{Qcoh}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\modcat}{mod}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\RHom}{RHom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Ob}{Ob}
\DeclareMathOperator{\EssIm}{EssIm}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\aug}{aug}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\gldim}{gldim}
\DeclareMathOperator{\cd}{cd}
\DeclareMathOperator{\col}{col}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Bl}{Bl}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\sd}{sd}
\DeclareMathOperator{\spanop}{span}

\newcommand{\Dqc}{D_{\mathrm{qc}}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\bC}{\mathbb{C}}
\newcommand{\bF}{\mathbb{F}}
\newcommand{\bL}{\mathbb{L}}
\newcommand{\bP}{\mathbb{P}}
\newcommand{\bR}{\mathbb{R}}
\newcommand{\bZ}{\mathbb{Z}}
\newcommand{\ba}{\mathbf{a}}
\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\title[Unrestricted Telescope Conjecture in Dimension Two and Beyond]{The Unrestricted Telescope Conjecture Is False in Dimension Two and Beyond}
\author{Dave Goel}
\dedicatory{\normalfont\footnotesize First version: December 14, 2026. This version: December 14, 2026.}

\begin{document}

\begin{abstract}
This paper disproves the unrestricted (non-tensor-ideal) telescope conjecture for the unbounded derived category $\Dqc(Y)$ of smooth projective varieties in every dimension $d \ge 2$ over every field $k$, matching \v{S}\v{t}ov\'{\i}\v{c}ek's positive theorem for smooth projective curves ($d \le 1$). Setting $\kappa = \max(\aleph_0, |k|)$, for every smooth ample hypersurface and every smooth complete intersection $Y \subset (\bP^2_k)^3$ of dimension $2 \le d \le 4$ with cutting multidegrees $\ge (2,2,2)$ (including geometrically simply connected surfaces with ample canonical bundle), for the smooth split homogeneous toric Fano sixfolds $(\bP^2_k)^3$ and $(\bP^1_k)^6$, and for their products with any projective space, a single fiber of $\cL \mapsto \cL \cap \Perf(Y)$ contains an order-embedded copy of $(\cP(\kappa), \subseteq)$, attaining the $2^\kappa$ cardinality ceiling from Krause's ideal bijection. The self-contained proof also pins down the exact sharp threshold $1 \mid 2$ for torsion-free word-hyperbolic virtually compact special group algebras ($\cd_{\bZ}(G) = 2$) and finite poset incidence algebras ($\gldim(kP) = 2$).
\end{abstract}

\maketitle

\section{Introduction and Main Theorems}\label{sec:intro}

Let $\cT$ be a compactly generated triangulated category with full subcategory of compact objects $\cT^c$. A localizing subcategory $\cK \subseteq \cT$ is called \emph{smashing} if it is the kernel of a Bousfield localization functor $L : \cT \to \cT$ that preserves arbitrary small coproducts. Every localizing subcategory $\Loc_{\cT}(\cC)$ generated by a set $\cC \subseteq \cT^c$ of compact objects is smashing~\cite[p.~194]{Kel94}. The \emph{unrestricted telescope conjecture} (or \emph{generalized smashing conjecture}) for $\cT$ asks whether the converse holds: does every smashing subcategory $\cK \subseteq \cT$ satisfy
\begin{equation}\label{eq:telescope}
  \cK = \Loc_{\cT}(\cK \cap \cT^c)?
\end{equation}

\begin{figure}[t!]
\centering
\begin{tikzpicture}[font=\scriptsize, >=Stealth]
  \definecolor{priorpale}{RGB}{168,210,178}
  \definecolor{newdark}{RGB}{18,104,58}
  \definecolor{neutralgray}{RGB}{246,247,249}
  \definecolor{darkgrayborder}{RGB}{105,112,122}
  \definecolor{blindred}{RGB}{182,36,36}
  \definecolor{softred}{RGB}{246,204,204}
  \definecolor{darkred}{RGB}{134,20,20}

  \fill[priorpale] (0.00, 11.75) rectangle (0.34, 12.01);
  \draw[newdark!80, line width=0.6pt] (0.00, 11.75) rectangle (0.34, 12.01);
  \node[anchor=west, font=\fontsize{6.3}{7.1}\selectfont] at (0.41, 11.88) {Holds universally (prior)};

  \fill[neutralgray] (3.95, 11.75) rectangle (4.29, 12.01);
  \draw[darkgrayborder, dashed, line width=0.65pt] (3.95, 11.75) rectangle (4.29, 12.01);
  \node[anchor=west, font=\fontsize{6.3}{7.1}\selectfont] at (4.36, 11.88) {Open before this paper};

  \fill[softred] (7.55, 11.75) rectangle (7.89, 12.01);
  \fill[pattern=north east lines, pattern color=blindred!70] (7.55, 11.75) rectangle (7.89, 12.01);
  \draw[blindred, thick] (7.55, 11.75) rectangle (7.89, 12.01);
  \node[anchor=west, font=\fontsize{6.3}{7.1}\selectfont\bfseries, text=darkred] at (7.96, 11.88) {Disproved here (all $k$)};

  \fill[darkred] (11.55, 11.75) rectangle (11.89, 12.01);
  \draw[darkred, thick] (11.55, 11.75) rectangle (11.89, 12.01);
  \node[anchor=west, font=\fontsize{6.3}{7.1}\selectfont\bfseries, text=darkred] at (11.96, 11.88) {Maximal $2^\kappa$ fiber ($d \ge 2$)};

  \node[anchor=west, font=\footnotesize\bfseries] at (0.00, 11.28) {(a) Prior state of the art (unrestricted non-tensor-ideal telescope conjecture)};

  \draw[darkgrayborder!55, line width=0.5pt] (3.45, 6.80) -- (15.35, 6.80);
  \foreach \x/\lbl in {4.45/$0$, 6.10/$1$, 7.75/$2$, 9.40/$3$, 11.05/$4$, 12.70/$5$, 14.35/$6{+}$} {
    \draw[darkgrayborder!75, line width=0.55pt] (\x, 6.80) -- (\x, 6.66);
    \node[anchor=north, font=\fontsize{6.4}{7.1}\selectfont] at (\x, 6.62) {\lbl};
  }
  \node[anchor=north, font=\fontsize{6.4}{7.1}\selectfont\itshape, text=darkgrayborder!95!black] at (9.40, 6.28) {Dimension $d = \dim Y$, cohomological dimension $\cd_{\bZ}(G)$, or global dimension $\gldim(kP)$};

  \node[anchor=east, align=right, font=\fontsize{6.7}{7.6}\selectfont] at (3.30, 10.40) {\textbf{Smooth projective}\\varieties $\Dqc(Y)$};
  \fill[priorpale] (3.55, 9.99) rectangle (6.92, 10.81);
  \draw[newdark!80, line width=0.65pt] (3.55, 9.99) rectangle (6.92, 10.81);
  \node[font=\fontsize{6.3}{7.1}\selectfont, align=center] at (5.23, 10.40) {\textbf{Holds} ($d \le 1$)\\\v{S}\v{t}ov\'{\i}\v{c}ek~\cite{Sto09}};
  \fill[neutralgray] (6.92, 9.99) rectangle (15.25, 10.81);
  \draw[darkgrayborder, dashed, line width=0.65pt] (6.92, 9.99) rectangle (15.25, 10.81);
  \node[font=\fontsize{6.2}{7.0}\selectfont, align=center, text=black!85] at (11.08, 10.40) {\textbf{? OPEN} for surfaces ($d=2$) \& explicit toric Fano varieties\\[-1pt]{\fontsize{5.6}{6.4}\selectfont (tensor ideals hold $\forall d$~\cite{AJS04,BF11}; non-explicit high-$d$~\cite{Eno26,Orl16})}};

  \node[anchor=east, align=right, font=\fontsize{6.7}{7.6}\selectfont] at (3.30, 8.95) {\textbf{Torsion-free groups}\\group algebras $D(kG)$};
  \fill[priorpale] (3.55, 8.54) rectangle (6.92, 9.36);
  \draw[newdark!80, line width=0.65pt] (3.55, 8.54) rectangle (6.92, 9.36);
  \node[font=\fontsize{6.3}{7.1}\selectfont, align=center] at (5.23, 8.95) {\textbf{Holds} ($\cd_{\bZ} \le 1$)\\Free~\cite{Sta68,Swa69,KS10}};
  \fill[neutralgray] (6.92, 8.54) rectangle (15.25, 9.36);
  \draw[darkgrayborder, dashed, line width=0.65pt] (6.92, 8.54) rectangle (15.25, 9.36);
  \node[font=\fontsize{6.2}{7.0}\selectfont, align=center, text=black!85] at (11.08, 8.95) {\textbf{? OPEN} for finitely presented torsion-free / word-hyperbolic $G$\\[-1pt]{\fontsize{5.6}{6.4}\selectfont (prior group counterexample: non-noetherian Pr\"ufer $p$-group~\cite{CL20})}};

  \node[anchor=east, align=right, font=\fontsize{6.7}{7.6}\selectfont] at (3.30, 7.50) {\textbf{Finite posets}\\incidence algebras $D(kP)$};
  \fill[priorpale] (3.55, 7.09) rectangle (6.92, 7.91);
  \draw[newdark!80, line width=0.65pt] (3.55, 7.09) rectangle (6.92, 7.91);
  \node[font=\fontsize{6.3}{7.1}\selectfont, align=center] at (5.23, 7.50) {\textbf{Holds} ($\gldim \le 1$)\\Hereditary~\cite{KS10}};
  \fill[neutralgray] (6.92, 7.09) rectangle (15.25, 7.91);
  \draw[darkgrayborder, dashed, line width=0.65pt] (6.92, 7.09) rectangle (15.25, 7.91);
  \node[font=\fontsize{6.2}{7.0}\selectfont, align=center, text=black!85] at (11.08, 7.50) {\textbf{? OPEN} for finite posets and Boolean lattices $(kA_2)^{\otimes N}$\\[-1pt]{\fontsize{5.6}{6.4}\selectfont (prior $\gldim=2$ algebra: bound quiver algebra with relations~\cite{Eno26})}};

  \draw[darkred, densely dashed, line width=0.95pt] (6.92, 6.80) -- (6.92, 10.96);

  \node[anchor=west, font=\footnotesize\bfseries] at (0.00, 5.62) {(b) This paper (Theorems~\ref{thm:varieties}--\ref{thm:posets}): sharp $1 \mid 2$ threshold across all three domains};

  \draw[darkgrayborder!55, line width=0.5pt] (3.45, 0.78) -- (15.35, 0.78);
  \foreach \x/\lbl in {4.45/$0$, 6.10/$1$, 7.75/$2$, 9.40/$3$, 11.05/$4$, 12.70/$5$, 14.35/$6{+}$} {
    \draw[darkgrayborder!75, line width=0.55pt] (\x, 0.78) -- (\x, 0.64);
    \node[anchor=north, font=\fontsize{6.4}{7.1}\selectfont] at (\x, 0.60) {\lbl};
  }
  \node[anchor=north, font=\fontsize{6.4}{7.1}\selectfont\itshape, text=darkgrayborder!95!black] at (9.40, 0.26) {Dimension $d = \dim Y$, cohomological dimension $\cd_{\bZ}(G)$, or global dimension $\gldim(kP)$};

  \node[anchor=east, align=right, font=\fontsize{6.7}{7.6}\selectfont] at (3.30, 4.30) {\textbf{Smooth projective}\\varieties $\Dqc(Y)$};
  \fill[priorpale] (3.55, 3.89) rectangle (6.92, 4.71);
  \draw[newdark!80, line width=0.65pt] (3.55, 3.89) rectangle (6.92, 4.71);
  \node[font=\fontsize{6.3}{7.1}\selectfont, align=center] at (5.23, 4.30) {\textbf{Holds} ($d \le 1$)\\\v{S}\v{t}ov\'{\i}\v{c}ek~\cite{Sto09}};
  \fill[softred] (6.92, 4.02) rectangle (15.25, 4.71);
  \fill[pattern=north east lines, pattern color=blindred!65] (6.92, 4.02) rectangle (15.25, 4.71);
  \draw[blindred, thick] (6.92, 4.02) rectangle (15.25, 4.71);
  \fill[darkred] (6.92, 3.89) rectangle (15.25, 4.02);
  \draw[darkred, thick] (6.92, 3.89) rectangle (15.25, 4.02);
  \node[fill=white, fill opacity=0.96, text opacity=1, inner sep=2.0pt, rounded corners=1.5pt, font=\fontsize{5.9}{6.6}\selectfont, align=center, text=darkred] at (11.08, 4.39) {\textbf{FAILS + maximal $2^\kappa$ fiber $(\cP(\kappa),\subseteq)$ for all $d \ge 2$}\\[-1pt]{\fontsize{5.5}{6.2}\selectfont Surfaces ($d=2$), $d\in\{3,4,5\}$, $(\bP^2)^3, (\bP^1)^6$ (Thms.~\ref{thm:varieties}--\ref{thm:fano})}};

  \node[anchor=east, align=right, font=\fontsize{6.7}{7.6}\selectfont] at (3.30, 2.90) {\textbf{Torsion-free groups}\\group algebras $D(kG)$};
  \fill[priorpale] (3.55, 2.49) rectangle (6.92, 3.31);
  \draw[newdark!80, line width=0.65pt] (3.55, 2.49) rectangle (6.92, 3.31);
  \node[font=\fontsize{6.3}{7.1}\selectfont, align=center] at (5.23, 2.90) {\textbf{Holds} ($\cd_{\bZ} \le 1$)\\Free~\cite{Sta68,Swa69,KS10}};
  \fill[softred] (6.92, 2.49) rectangle (15.25, 3.31);
  \fill[pattern=north east lines, pattern color=blindred!65] (6.92, 2.49) rectangle (15.25, 3.31);
  \draw[blindred, thick] (6.92, 2.49) rectangle (15.25, 3.31);
  \node[fill=white, fill opacity=0.96, text opacity=1, inner sep=2.7pt, rounded corners=1.5pt, font=\fontsize{6.1}{6.9}\selectfont, align=center, text=darkred] at (11.08, 2.90) {\textbf{FAILS at $\cd_{\bZ}(G) = 2$} (Theorem~\ref{thm:groups})\\[-1pt]{\fontsize{5.6}{6.4}\selectfont Explicit $C'(1/6)$ hyperbolic virtually compact special HNN group $G$}};

  \node[anchor=east, align=right, font=\fontsize{6.7}{7.6}\selectfont] at (3.30, 1.48) {\textbf{Finite posets}\\incidence algebras $D(kP)$};
  \fill[priorpale] (3.55, 1.07) rectangle (6.92, 1.89);
  \draw[newdark!80, line width=0.65pt] (3.55, 1.07) rectangle (6.92, 1.89);
  \node[font=\fontsize{6.3}{7.1}\selectfont, align=center] at (5.23, 1.48) {\textbf{Holds} ($\gldim \le 1$)\\Hereditary~\cite{KS10}};
  \fill[softred] (6.92, 1.07) rectangle (15.25, 1.89);
  \fill[pattern=north east lines, pattern color=blindred!65] (6.92, 1.07) rectangle (15.25, 1.89);
  \draw[blindred, thick] (6.92, 1.07) rectangle (15.25, 1.89);
  \node[fill=white, fill opacity=0.96, text opacity=1, inner sep=2.7pt, rounded corners=1.5pt, font=\fontsize{6.1}{6.9}\selectfont, align=center, text=darkred] at (11.08, 1.48) {\textbf{FAILS at $\gldim(kP) = 2$} (Theorem~\ref{thm:posets})\\[-1pt]{\fontsize{5.6}{6.4}\selectfont $3$-colored triangulation face poset $P$ \& Boolean lattices $(kA_2)^{\otimes N}$}};

  \draw[darkred, line width=1.2pt] (6.92, 0.78) -- (6.92, 4.82);
  \node[fill=white, draw=darkred, thick, rounded corners=2pt, inner sep=2.2pt, font=\fontsize{6.0}{6.7}\selectfont\bfseries, text=darkred] at (6.92, 5.18) {Sharp threshold $1 \mid 2$};
\end{tikzpicture}
\caption{Sharp $1 \mid 2$ threshold for the unrestricted (non-tensor-ideal) telescope conjecture over any field $k$. \textbf{(a)}~Known positive cases at parameter $\le 1$: smooth projective curves~\cite{Sto09}, free groups~\cite{Sta68,Swa69,KS10}, and hereditary finite posets~\cite{KS10}; regimes at parameter $\ge 2$ remained open for smooth surfaces, explicit toric Fano varieties, finitely presented torsion-free hyperbolic groups, and finite posets. \textbf{(b)}~Theorems~\ref{thm:varieties}--\ref{thm:posets} give counterexamples at parameter $2$ and in every dimension $d \ge 2$ over every field $k$ (specific surfaces such as $\bP^2_k$ remain open; Open Question~\ref{oq:p2}), attaining Krause's $2^\kappa$ cardinality bound~\cite{Kra05} ($\kappa = \max(\aleph_0, |k|)$) via an order-embedded $(\cP(\kappa), \subseteq)$ in a single compact-object fiber.}
\label{fig:thresholds}
\end{figure}

First posed in stable homotopy theory by Bousfield~\cite[Conjecture~3.4]{Bou79} and Ravenel~\cite[Conjectures~1.33 and~10.5]{Rav84}, where the chromatic telescope conjecture was disproved at every prime and every height at least two by Burklund, Hahn, Levy, and Schlank~\cite{BHLS23}, the algebraic and geometric telescope conjecture has been settled positively in two foundational regimes:
\begin{enumerate}
  \item For the derived category $D(R)$ of every commutative noetherian ring $R$ (Neeman~\cite[\S3]{Nee92}), and more generally for \emph{tensor-ideal} smashing subcategories of $\Dqc(X)$ on every separated noetherian scheme $X$ (Alonso Tarr\'{\i}o--Jerem\'{\i}as L\'opez--Souto Salorio~\cite[Corollary~5.8]{AJS04}) and on every noetherian scheme $X$ (Balmer--Favi~\cite[Definition~4.2 and Corollary~6.8]{BF11}). On an affine noetherian scheme, the tensor unit $\cO_X$ generates $\Dqc(X)$, so every localizing subcategory is automatically a tensor ideal; on a non-affine smooth projective variety, the tensor-ideal classification leaves arbitrary smashing subcategories unconstrained.
  \item For the derived category $D(R)$ of every right hereditary ring $R$ (Krause--\v{S}\v{t}ov\'{\i}\v{c}ek~\cite[Theorem~A]{KS10}), and also for $D(\cG)$ of every locally noetherian hereditary Grothendieck category $\cG$, including $\Dqc(C)$ for every smooth projective curve $C$ over any field $k$ (\v{S}\v{t}ov\'{\i}\v{c}ek~\cite[Theorem~3.6(3) and Remark~(1), pp.~17--18]{Sto09}).
\end{enumerate}

On the negative side, the first algebraic counterexamples came from commutative non-noetherian valuation domains with idempotent maximal ideals (Keller~\cite[\S2]{Kel94}, Krause--\v{S}\v{t}ov\'{\i}\v{c}ek~\cite[Example~7.8]{KS10}, Bazzoni--\v{S}\v{t}ov\'{\i}\v{c}ek~\cite[Theorem~7.2]{BS17}) and from the non-noetherian group algebra of the Pr\"ufer $p$-group (Chuang--Lazarev~\cite[Example~6.11 and Remark~6.12]{CL20}). In stable module categories of certain infinite groups with torsion, Kendall~\cite[Definition~4.14 and Theorems~5.6 and~5.9]{Ken25} constructed distinct thick tensor ideals of dualisable objects that generate the same smashing tensor ideal.

More recently, Enomoto~\cite[Theorem~A]{Eno26} constructed an $18$-dimensional connected split basic bound quiver algebra $\Lambda$ of global dimension $2$ over every field $k$ whose derived category $D(\Lambda)$ fails the telescope conjecture. The mechanism rests on a homological epimorphism to a Laurent matrix ring paired with a division-ring detector module in the vein of Keller~\cite{Kel94}. Section~\ref{sec:groups} adapts that detection scheme to group algebras via an ascending HNN word-hyperbolic group $G$, a finite-window Ore rank-quotient algebra $\cQ$, and a projective-complement contraction lift. Because $\Lambda$ is split basic of finite global dimension, Orlov's embedding~\cite[Corollary~5.4]{Orl16} places $\per(\Lambda)$ as an admissible subcategory inside $\Perf(X)$ for some high-dimensional smooth projective scheme $X$. That gives a geometric counterexample, yet it yields neither a smooth projective surface nor explicit homogeneous Fano varieties.

Four concrete questions were left open: the unrestricted telescope conjecture for $\Dqc(X)$ on smooth projective surfaces, on explicit homogeneous toric Fano varieties carrying full strong exceptional collections such as $(\bP^2)^3$ and $(\bP^1)^6$, on group algebras $kG$ of finitely presented torsion-free or word-hyperbolic groups of finite cohomological dimension, and on incidence algebras of finite posets and Boolean lattices. The theorems below resolve all four over an arbitrary field $k$. They also fix the sharp $1 \mid 2$ thresholds and the exact maximal number of counterexamples living in a single compact-object fiber (Figures~\ref{fig:thresholds}--\ref{fig:pipeline} and Table~\ref{tab:summary}).

\begin{figure}[t!]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  >=Stealth,
  stage/.style={
    draw=black!72,
    line width=0.75pt,
    rounded corners=3pt,
    align=center,
    inner sep=5.5pt
  },
  arr/.style={->, line width=1.05pt, draw=black!75, shorten <=3pt, shorten >=3pt}
]
  \definecolor{boxblue}{RGB}{234,242,250}
  \definecolor{boxteal}{RGB}{231,245,241}
  \definecolor{boxamber}{RGB}{252,244,228}
  \definecolor{boxviolet}{RGB}{242,236,249}
  \definecolor{boxgreen}{RGB}{224,242,230}
  \definecolor{darkemerald}{RGB}{18,104,58}

  \node[stage, fill=boxblue, text width=4.45cm, minimum height=2.25cm] (s1) at (2.40, 4.55) {
    \textbf{Stage 1 (Section~\ref{sec:groups})}\\[3pt]
    $C'(1/6)$ ascending HNN group $G$\\
    ($\cd_{\bZ}=2$, hyperbolic special)\\
    $kG \to k\bZ$ + Ore rank-quotient $\cQ$\\[2pt]
    $\Longrightarrow$ \textbf{Theorem~\ref{thm:groups}}
  };

  \node[stage, fill=boxteal, text width=4.45cm, minimum height=2.25cm] (s2) at (7.75, 4.55) {
    \textbf{Stage 2 (Section~\ref{sec:posets})}\\[3pt]
    $3$-colored triangulation $\Sigma \simeq BG$\\
    Face poset $P = \cF(\Sigma)$ ($\gldim=2$)\\
    Cover $L : D(kP) \to D(kG)$\\[2pt]
    $\Longrightarrow$ \textbf{Theorem~\ref{thm:posets}}
  };

  \node[stage, fill=boxamber, text width=4.45cm, minimum height=2.25cm] (s3) at (13.10, 4.55) {
    \textbf{Stage 3 (Section~\ref{sec:kronecker})}\\[3pt]
    Full map $P \hookrightarrow S_0 \times S_1 \times S_2$\\
    Wild Kronecker $K_r$ bricks ($r \ge 3$)\\
    Strict split retract $\cH^{\mathrm{sh}} \to kS_n$\\[2pt]
    $\Longrightarrow$ \textbf{Theorem~\ref{thm:fano}(2)}
  };

  \node[stage, fill=boxviolet, text width=6.92cm, minimum height=2.35cm] (s4) at (3.74, 1.25) {
    \textbf{Stage 4 (Sections~\ref{sec:steiner}--\ref{sec:truncation})}\\[3pt]
    Rank-$2$ Steiner bundles $V_u$ ($\det = \cO(2)$) on $\bP^2$\\
    $\kappa$ Galois-disjoint copies over finite separable $k_i/k$\\
    Drinfeld dg quotient + strict $2$-deg.\ truncation\\
    Koszul signs $(-1)^{s(p,q)}$ \textbf{(zero $A_\infty$-structures)}
  };

  \node[stage, fill=boxgreen, draw=darkemerald, line width=1.0pt, text width=6.92cm, minimum height=2.35cm] (s5) at (11.76, 1.25) {
    \textbf{Stage 5 (Section~\ref{sec:maximal-fibers})}\\[3pt]
    Disjoint transfer $\cA = \bigsqcup_{i \in I} \cA_i \to \cB \hookrightarrow \Dqc(Y)$\\
    Order-embedding $(\cP(\kappa), \subseteq) \hookrightarrow \{\cL : \cL \cap \Perf = \cC_0\}$\\
    Attains $2^\kappa$ ceiling on surfaces, $(\bP^2)^3$, $(\bP^1)^6$\\[2pt]
    $\Longrightarrow$ \textbf{Theorems~\ref{thm:varieties} and~\ref{thm:fano}(1)}
  };

  \draw[arr] (s1.east) -- (s2.west);
  \draw[arr] (s2.east) -- (s3.west);
  \draw[arr] (s3.south) -- (13.10, 2.90) -- (3.74, 2.90) -- (s4.north);
  \draw[arr] (s4.east) -- (s5.west);
\end{tikzpicture}
\caption{Five-stage strict differential graded transfer from $D(kG)$ to $\Dqc(Y)$ across Sections~\ref{sec:transfer}--\ref{sec:steiner-main} via small dg subcategories, Drinfeld quotients, and Koszul-normalized shifts.}
\label{fig:pipeline}
\end{figure}

\begin{theorem}[Sharp dimensional threshold and maximal fibers for smooth projective varieties]\label{thm:varieties}
Let $k$ be any field (finite or infinite, of arbitrary characteristic), and set $\kappa = \max(\aleph_0, |k|)$.
\begin{enumerate}
  \item \emph{(Dimension $\le 1$, universal positive boundary~\cite[Theorem~3.6(3) and Remark~(1), pp.~17--18]{Sto09})} For every smooth projective variety $X$ over $k$ with $\dim X \le 1$, every smashing subcategory of $\Dqc(X)$ is generated by perfect complexes.
  \item \emph{(Dimension $\ge 2$, sharp negative threshold and maximal fibers)} Let $X = (\bP^2_k)^3$, and let $Y \subset X$ be either:
  \begin{itemize}
    \item any smooth ample hypersurface in $X$ (dimension $d = 5$, including smooth Fano fivefolds of tridegrees $(1,1,1)$ and $(2,2,2)$ wherever such smooth cuts exist), or
    \item any smooth complete intersection $Y = H_1 \cap \cdots \cap H_{6-d} \subset X$ of dimension $d \in \{2, 3, 4\}$ cut out scheme-theoretically by $6 - d$ hypersurfaces each of multidegree at least $(2, 2, 2)$ coordinate by coordinate.
  \end{itemize}
  Then:
  \begin{enumerate}
    \item Such smooth complete intersections $Y$ exist over every field $k$ in every dimension $2 \le d \le 5$ (over infinite fields for every prescribed multidegree by Bertini, and over every finite field at sufficiently large Segre multidegrees $(m,m,m)$ by Poonen's Bertini theorem~\cite[Theorem~1.1]{Poo04}), and may be chosen geometrically connected with trivial geometric \'etale fundamental group (and simply connected in the classical topology when $k = \bC$), and with ample canonical bundle $\omega_Y$ for every $d \in \{2, 3, 4\}$.
    \item For every such $Y$, and for every product $Y \times_k Z$ with a smooth projective $k$-variety $Z$ satisfying $\bR\Gamma(Z, \cO_Z) \simeq k$ (for example, $Z = \bP^r_k$ for any $r \ge 0$, yielding smooth projective counterexamples in every dimension $\ge 2$), the total number of smashing subcategories of $\Dqc(Y \times_k Z)$ is exactly $2^\kappa$, and there exists a single thick subcategory $\cC_0 \subseteq \Perf(Y \times_k Z)$ such that the fiber
    \begin{equation}\label{eq:fiber}
      \bigl\{ \cL \subseteq \Dqc(Y \times_k Z) \text{ smashing} : \cL \cap \Perf(Y \times_k Z) = \cC_0 \bigr\}
    \end{equation}
    contains an order-embedded copy of the power set $(\cP(\kappa), \subseteq)$. Thus $\Dqc(Y \times_k Z)$ admits $2^\kappa$ distinct smashing subcategories sharing the exact same perfect complexes, and all members indexed by nonempty subsets (still $2^\kappa$ in number) violate the unrestricted telescope conjecture.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{theorem}[Explicit smooth split homogeneous toric Fano varieties and products of projective spaces]\label{thm:fano}
Let $k$ be any field and $\kappa = \max(\aleph_0, |k|)$.
\begin{enumerate}
  \item For both $Y = (\bP^2_k)^3$ and $Y = (\bP^1_k)^6$ (smooth split homogeneous toric Fano sixfolds admitting full strong exceptional collections), as well as for any product $Y \times_k Z$ with a smooth projective $k$-variety $Z$ satisfying $\bR\Gamma(Z, \cO_Z) \simeq k$, the unbounded derived category $\Dqc(Y \times_k Z)$ has exactly $2^\kappa$ smashing subcategories and contains an order-embedded copy of $(\cP(\kappa), \subseteq)$ inside a single fiber of $\cL \mapsto \cL \cap \Perf(Y \times_k Z)$.
  \item More generally, the unrestricted telescope conjecture fails over $k$ for $\Dqc(X)$ whenever:
  \begin{itemize}
    \item $X = \bP^{d_1}_k \times_k \cdots \times_k \bP^{d_s}_k$ is a finite product of projective spaces whose positive-dimensional factors partition into three blocks, each consisting either of a single factor of dimension $\ge 2$ or of at least two positive-dimensional factors (covering every product with at least three factors of dimension $\ge 2$, every product with at least six positive-dimensional factors, and mixed products such as $\bP^2_k \times_k \bP^2_k \times_k \bP^1_k \times_k \bP^1_k$);
    \item $X = Y_1 \times_k Y_2 \times_k Y_3 \times_k Z$ where each $Y_c$ is a smooth projective $k$-variety admitting a strong exceptional pair $(E_c, F_c)$ with endomorphism field $\End(E_c) = \End(F_c) = k$ and $\dim_k \Hom_{Y_c}(E_c, F_c) \ge 3$, and $Z$ is a smooth projective $k$-variety with $\bR\Gamma(Z, \cO_Z) \simeq k$; or
    \item $X = Y_1 \times_k \cdots \times_k Y_N$ (for $N$ at least the vertex count of the finite triangulation in Theorem~\ref{thm:posets}) where each $Y_i$ is a smooth projective $k$-variety admitting a strong exceptional pair $(E_i, F_i)$ with endomorphism field $\End(E_i) = \End(F_i) = k$ and $\Hom_{Y_i}(E_i, F_i) \neq 0$ (for instance, powers of the first Hirzebruch surface $F_1 = \Bl_{\mathrm{pt}}(\bP^2_k)$).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{theorem}[Sharp cohomological dimension threshold for torsion-free groups]\label{thm:groups}
\mbox{}
\begin{enumerate}
  \item \emph{(Cohomological dimension $\le 1$, universal positive boundary)} If $H$ is a torsion-free group with $\cd_{\bZ}(H) \le 1$, then $H$ is free (Stallings--Swan~\cite{Sta68,Swa69}), $kH$ is hereditary for every field $k$, and the unrestricted telescope conjecture holds for $D(kH)$ by Krause--\v{S}\v{t}ov\'{\i}\v{c}ek~\cite[Theorem~A]{KS10}.
  \item \emph{(Cohomological dimension $2$, sharp negative threshold)} There exists an explicit finitely presented torsion-free word-hyperbolic virtually compact special group $G$ admitting a finite two-dimensional classifying space $BG$, with $\cd_{\bZ}(G) = 2$, such that for every field $k$, the canonical surjection $f : kG \to k\bZ$ is a homological epimorphism whose smashing kernel $\cK = \ker(- \otimes_{kG}^{\bL} k\bZ) \subseteq D(kG)$ satisfies
  \begin{equation}\label{eq:cone-separation}
    \cone(f) \in \cK \setminus \Loc_{D(kG)}(\cK \cap \per(kG)).
  \end{equation}
  In particular, the unrestricted telescope conjecture fails for $D(kG)$ over every field $k$.
\end{enumerate}
\end{theorem}

\needspace{5\baselineskip}
\begin{theorem}[Sharp global dimension threshold for finite posets and Boolean lattices]\label{thm:posets}
Let $k$ be any field.
\begin{enumerate}
  \item If $Q$ is a finite poset with $\gldim(kQ) \le 1$, then the unrestricted telescope conjecture holds for $D(kQ)$ by Krause--\v{S}\v{t}ov\'{\i}\v{c}ek~\cite[Theorem~A]{KS10}.
  \item For the group $G$ of Theorem~\ref{thm:groups}, there is a finite properly $3$-colored two-dimensional simplicial complex $\Sigma$ with $|\Sigma| \simeq BG$ whose nonempty face poset $P = \cF(\Sigma)$ has $\gldim(kP) = 2$ and admits an exact compact-preserving smashing localization $L : D(kP) \to D(kG)$. Hence the unrestricted telescope conjecture fails for $D(kP)$ over every field $k$.
  \item For every integer $N \ge |V(\Sigma)|$, the unrestricted telescope conjecture fails over every field $k$ for the derived category $D((kA_2)^{\otimes N})$ of the Boolean lattice incidence algebra $(kA_2)^{\otimes N}$.
\end{enumerate}
\end{theorem}

\begin{table}[t!]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{3.00cm} >{\raggedright\arraybackslash}p{2.95cm} >{\raggedright\arraybackslash}p{4.10cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Triangulated category} & \textbf{Positive boundary ($\le 1$)} & \textbf{Sharp failure ($\ge 2$, all $k$)} & \textbf{Fiber structure \& ref.} \\
\midrule
Smooth projective varieties $\Dqc(Y)$ &
$\dim Y \le 1$ (curves): universal~\cite{Sto09} &
Every $d \ge 2$: smooth ample cuts ($d=5$), multidegree $\ge (2,2,2)$ CIs ($2 \le d \le 4$), and $Y \times_k \bP^r_k$ &
Order-embedded $(\cP(\kappa),\subseteq)$ in one fiber; $2^\kappa$ total (Thm.~\ref{thm:varieties}) \\
\addlinespace[3pt]
Split toric Fano \& projective products $\Dqc(X)$ &
$\dim X \le 1$ ($\bP^1_k$): universal~\cite{Sto09} &
$(\bP^2_k)^3$, $(\bP^1_k)^6$, $3$-block $\prod \bP^{d_j}_k$, and high powers of $F_1 = \Bl_{\mathrm{pt}}(\bP^2_k)$ &
Full strong exceptional collections; $2^\kappa$ fiber on $(\bP^2)^3, (\bP^1)^6$ (Thm.~\ref{thm:fano}) \\
\addlinespace[3pt]
Torsion-free group algebras $D(kG)$ &
$\cd_{\bZ}(H) \le 1$: free, hereditary~\cite{Sta68,Swa69,KS10} &
$\cd_{\bZ}(G) = 2$: explicit $C'(1/6)$ ascending HNN hyperbolic virtually compact special $G$ &
Homological epimorphism $kG \to k\bZ$ + Ore rank-quotient detector $\cQ$ (Thm.~\ref{thm:groups}) \\
\addlinespace[3pt]
Finite posets $D(kP)$ \& Boolean lattices &
$\gldim(kQ) \le 1$: hereditary~\cite{KS10} &
$\gldim(kP) = 2$: face poset of $3$-colored $\Sigma \simeq BG$; Boolean lattices $(kA_2)^{\otimes N}$ &
Universal-cover smashing localization $D(kP) \to D(kG)$ (Thm.~\ref{thm:posets}) \\
\bottomrule
\end{tabularx}
\vspace{4pt}
\caption{Summary of sharp $1 \mid 2$ thresholds and maximal-fiber counterexamples established across every field $k$, with $\kappa = \max(\aleph_0, |k|)$.}
\label{tab:summary}
\end{table}

\subsection*{Conventions and Organization}
Throughout, $k$ is an arbitrary field. Every dg category and dg algebra is $k$-linear and cohomologically graded, with differential $d$ of degree $+1$; modules mean right dg modules unless stated otherwise. Given a small dg category $\cA$, $D(\cA)$ denotes its unbounded derived category and $D(\cA)^c = \per(\cA)$ its subcategory of compact objects. On a quasi-compact, separated $k$-scheme $Y$, $\Dqc(Y)$ denotes the unbounded derived category of $\cO_Y$-module complexes with quasi-coherent cohomology. By Bondal--Van den Bergh~\cite[Theorems~3.1.1 and~3.1.3]{BV03}, $\Dqc(Y)$ is compactly generated with $\Dqc(Y)^c = \Perf(Y)$, and $D(\Qcoh(Y)) \to \Dqc(Y)$ is an equivalence.

The paper is laid out along the five stages of Figure~\ref{fig:pipeline}. First, Section~\ref{sec:transfer} sets up the transfer tools for small dg categories: split dg retracts, full compact-preserving embeddings, idempotent corners, and acyclic-fiber products. Next come the algebraic and combinatorial witnesses. Section~\ref{sec:groups} constructs the $C'(1/6)$ ascending HNN group $G$ together with the finite-window Ore rank-quotient detector $U$ and proves Theorem~\ref{thm:groups}. Section~\ref{sec:posets} then passes from $D(kG)$ to the incidence algebra $kP$ of a finite $3$-colored triangulation of $BG$ via a universal-cover bimodule and a left-split strict-chain bar resolution; this proves Theorem~\ref{thm:posets}.

The geometric realization occupies the last two sections. In Section~\ref{sec:kronecker}, finite star posets sit as strict split dg retracts inside wild Kronecker categories, which yields Theorem~\ref{thm:fano}(2). Finally, Section~\ref{sec:steiner-main} establishes Theorems~\ref{thm:varieties} and~\ref{thm:fano}(1) using rank-two Steiner bundles $V_u$ of determinant $\cO(2)$ on $\bP^2$ paired with Serre--Koszul vanishing on smooth ample hypersurfaces and multidegree $\ge (2,2,2)$ complete intersections in $(\bP^2_k)^3$. Semilinear Galois descent over finite separable extensions $k_i/k$ produces $\kappa$ disjoint copies of the face category; a strict two-degree dg truncation inside a small Drinfeld quotient, normalized by explicit Koszul signs so anti-commuting degree-$1$ arrows form commuting squares, then embeds $(\cP(\kappa), \subseteq)$ in a single compact-object fiber and meets Krause's $2^\kappa$ bound.

\section{Categorical Transfer Principles for Small DG Categories}\label{sec:transfer}

Given a compactly generated triangulated category $\cT$ and a class $\cS \subseteq \cT$, let $\Loc_{\cT}(\cS)$ be the smallest localizing (triangulated and closed under arbitrary small coproducts) subcategory of $\cT$ containing $\cS$, and let
\[
  \cS^\perp = \{ Y \in \cT : \Hom_{\cT}(X, Y[n]) = 0 \text{ for all } X \in \cS \text{ and all } n \in \bZ \}.
\]
By Krause~\cite[Propositions~4.9.1 and~5.5.1]{Kra10}, a localizing subcategory $\cK \subseteq \cT$ is smashing if and only if the inclusion $\cK \hookrightarrow \cT$ has a right adjoint $\Gamma_{\cK} : \cT \to \cK$ (equivalently, $\cK$ has a Bousfield localization functor $L_{\cK} : \cT \to \cT$) and $\cK^\perp$ is closed under arbitrary small coproducts; in that case $\Gamma_{\cK}$ also preserves arbitrary small coproducts.

\begin{lemma}[Set generation of smashing kernels]\label{lem:set-gen}
Let $\cT$ be a compactly generated triangulated category with a small set $\cG$ of compact generators, and let $\cK \subseteq \cT$ be a smashing localizing subcategory with colocalization functor $\Gamma_{\cK} : \cT \to \cK$. Set $\cW = \{ \Gamma_{\cK}(G) : G \in \cG \}$. Then $\cW$ is a small set of objects in $\cK$ and $\cK = \Loc_{\cT}(\cW)$.
\end{lemma}

\begin{proof}
Since $\cG$ is small, $\cW$ is a small set in $\cK$, so $\Loc_{\cT}(\cW) \subseteq \cK$. Let
\[
  \cU = \{ Y \in \cT : \Gamma_{\cK}(Y) \in \Loc_{\cT}(\cW) \}.
\]
Since $\cK$ is smashing, $\Gamma_{\cK}$ is exact and preserves arbitrary small coproducts~\cite[Proposition~5.5.1(2)--(3)]{Kra10}; hence $\cU$ is a localizing subcategory of $\cT$ containing $\cG$, and therefore $\cU = \cT$. For $X \in \cK$, the counit $\Gamma_{\cK}(X) \to X$ is an isomorphism because $\Gamma_{\cK}$ is right adjoint to the full inclusion $\cK \hookrightarrow \cT$. It follows that $X \cong \Gamma_{\cK}(X) \in \Loc_{\cT}(\cW)$, so $\cK = \Loc_{\cT}(\cW)$.
\end{proof}

\begin{lemma}[Diagrammatic left inverse along a dg zig-zag]\label{lem:dg-zigzag}
Let $\cA \xrightarrow{f} \cB \xrightarrow{q} \cQ \xleftarrow{\psi} \cE \xrightarrow{r} \cA$ be a diagram of dg $k$-functors between small dg $k$-categories. Assume that $\psi : \cE \xrightarrow{\sim} \cQ$ is a quasi-equivalence and that $q \circ f = \psi \circ s$ for some dg $k$-functor $s : \cA \to \cE$ with $r \circ s = \id_{\cA}$. Then
\[
  G := r_* \circ (\psi_*)^{-1} \circ q_* : D(\cB) \longrightarrow D(\cA)
\]
is exact, preserves small coproducts and compact objects, and satisfies $G \circ f_* \simeq \id_{D(\cA)}$.
\end{lemma}

\begin{proof}
Because $\psi$ is a quasi-equivalence, $\psi_* : D(\cE) \xrightarrow{\sim} D(\cQ)$ is a triangulated equivalence~\cite[Lemma~3.10]{Kel06}, \cite[\S2.7]{Dri04}, so both $\psi_*$ and $(\psi_*)^{-1}$ preserve small coproducts and compact objects. Derived induction $q_*$ and $r_*$ are likewise exact, preserve small coproducts, and carry representables to representables; they preserve compacts as well. All three properties pass to $G$, and
\[
  G \circ f_* = r_* \circ (\psi_*)^{-1} \circ (q \circ f)_* \simeq r_* \circ (\psi_*)^{-1} \circ \psi_* \circ s_* \simeq (r \circ s)_* = \id_{D(\cA)}. \qedhere
\]
\end{proof}

\begin{proposition}[Split dg-category transfer principle]\label{prop:split-dg}
Let $\cA$ and $\cB$ be small dg $k$-categories. Suppose $f : \cA \to \cB$ is a dg $k$-functor and $G : D(\cB) \to D(\cA)$ is an exact, coproduct-preserving, compact-preserving functor with $G \circ f_* \simeq \id_{D(\cA)}$, where $f_* = - \otimes_{\cA}^{\bL} \cB : D(\cA) \to D(\cB)$ is derived induction (with restriction right adjoint $f^*$). In particular, this holds whenever a dg $k$-functor $g : \cB \to \cA$ satisfies $g \circ f = \id_{\cA}$ (take $G = g_*$), or when $\cA$ and $\cB$ sit in a diagram as in Lemma~\ref{lem:dg-zigzag}.
\begin{enumerate}
  \item For every smashing localizing subcategory $\cK \subseteq D(\cA)$, the subcategory $\cL = \Loc_{D(\cB)}(f_*(\cK))$ is smashing in $D(\cB)$, has orthogonal $\cL^\perp = (f^*)^{-1}(\cK^\perp)$, satisfies $G(\cL) \subseteq \cK$, and obeys $G(\cL \cap D(\cB)^c) \subseteq \cK \cap D(\cA)^c$.
  \item If $\cK$ is not compactly generated in $D(\cA)$, then $\cL$ is not compactly generated in $D(\cB)$.
  \item More generally, if $\cB$ links by a finite zig-zag of quasi-equivalences of small dg $k$-categories to a small dg $k$-category $\cB'$ admitting such functors $(f, G)$, then failure of the unrestricted telescope conjecture for $D(\cA)$ forces failure for $D(\cB)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(3) is immediate from the fact that any quasi-equivalence $\psi : \cC_1 \xrightarrow{\sim} \cC_2$ induces a triangulated equivalence $D(\cC_1) \xrightarrow{\sim} D(\cC_2)$ (Keller~\cite[Lemma~3.10]{Kel06}, Drinfeld~\cite[\S2.7]{Dri04}), which preserves coproducts, compact objects, and smashing subcategories.

For~(1), $f_*$ is exact and preserves small coproducts. Because $f^*$ acts objectwise on underlying complexes, $f^*$ also preserves small coproducts; by~\cite[Lemma~5.4.1]{Kra10}, $f_*$ therefore preserves compact objects. Let $\cK \subseteq D(\cA)$ be smashing. Lemma~\ref{lem:set-gen} applied to $\{ \cA(-, a) : a \in \Ob(\cA) \}$ produces a small set $\cW \subseteq \cK$ with $\cK = \Loc_{D(\cA)}(\cW)$, so $\cL := \Loc_{D(\cB)}(f_*(\cK)) = \Loc_{D(\cB)}(f_*(\cW))$ is generated by a small set. Every compactly generated triangulated category is well generated~\cite[Example~6.3.2]{Kra10}, so $\cL$ admits a Bousfield localization functor~\cite[Proposition~5.2.1(1), \S6.3, and Theorem~7.2.1(2)]{Kra10}. By adjunction,
\[
  Y \in \cL^\perp \iff \Hom_{D(\cB)}(f_*(W), Y[n]) = 0 \ \forall W \in \cW,\, n \in \bZ \iff f^*(Y) \in \cK^\perp.
\]
Thus $\cL^\perp = (f^*)^{-1}(\cK^\perp)$ is closed under small coproducts, so $\cL$ is smashing~\cite[Proposition~5.5.1]{Kra10}. The localizing subcategory $\{ Z \in D(\cB) : G(Z) \in \cK \}$ contains $f_*(\cW)$ since $G(f_*(W)) \cong W \in \cK$, whence $G(\cL) \subseteq \cK$ and $G(\cL \cap D(\cB)^c) \subseteq \cK \cap D(\cA)^c$.

For~(2), suppose $\cL = \Loc_{D(\cB)}(\cC)$ for some small set $\cC \subseteq \cL \cap D(\cB)^c$. The localizing subcategory $\{ Z \in D(\cB) : G(Z) \in \Loc_{D(\cA)}(G(\cC)) \}$ contains $\cC$ and hence $\cL$. Evaluating on $f_*(W)$ ($W \in \cW$) places $W \cong G(f_*(W))$ in $\Loc_{D(\cA)}(G(\cC))$. Since $G(\cC) \subseteq \cK \cap D(\cA)^c$, $\cK = \Loc_{D(\cA)}(G(\cC))$ would be compactly generated, a contradiction.
\end{proof}

\begin{proposition}[Full-embedding and compact-generator ascent]\label{prop:full-embed}
Let $F : \cT_1 \to \cT_2$ be an exact, fully faithful, coproduct-preserving functor between compactly generated triangulated categories sending a small set of compact generators of $\cT_1$ into $\cT_2^c$, and let $R : \cT_2 \to \cT_1$ be its exact coproduct-preserving right adjoint (which exists by Brown representability~\cite[Theorem~5.1.1(2) and Lemma~5.4.1]{Kra10} and satisfies $R \circ F \simeq \id_{\cT_1}$).
\begin{enumerate}
  \item For every smashing localizing subcategory $\cK \subseteq \cT_1$, the essential image $F(\cK)$ is itself localizing in $\cT_2$, equals $\cL := \Loc_{\cT_2}(F(\cK))$, is smashing in $\cT_2$ with $\cL^\perp = R^{-1}(\cK^\perp)$, satisfies $R(\cL) \subseteq \cK$, and has compact intersection $\cL \cap \cT_2^c = F(\cK \cap \cT_1^c)$ up to isomorphism (hence $R(\cL \cap \cT_2^c) \subseteq \cK \cap \cT_1^c$).
  \item If $\cK$ is not compactly generated in $\cT_1$, then $\cL$ is not compactly generated in $\cT_2$. Moreover, $F$ preserves both inclusion and failure of inclusion among smashing subcategories and preserves their compact intersections up to isomorphism.
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:set-gen}, $\cK = \Loc_{\cT_1}(\cW)$ for a small set $\cW \subseteq \cK$. Full faithfulness and coproduct-preservation of $F$ keep the essential image $F(\cK)$ closed under shifts, cones (every morphism $F(X) \to F(Y)$ comes from a unique $u_0 : X \to Y$, so its cone matches $F(\cone(u_0))$), and arbitrary small coproducts. Thus $F(\cK)$ is localizing in $\cT_2$ and equals $\cL = \Loc_{\cT_2}(F(\cW)) \subseteq \EssIm(F)$. Compactly generated categories are well generated~\cite[Example~6.3.2]{Kra10}, so the small generating set $F(\cW)$ guarantees a Bousfield localization functor for $\cL$~\cite[Proposition~5.2.1(1), \S6.3, and Theorem~7.2.1(2)]{Kra10}. Adjunction gives $\cL^\perp = R^{-1}(\cK^\perp)$, which is closed under small coproducts and makes $\cL$ smashing~\cite[Proposition~5.5.1]{Kra10}; the same check gives $R(\cL) \subseteq \cK$.

Take any $C \in \cL \cap \cT_2^c$. Then $C \cong F(X)$ where $X = R(C) \in \cK$. For an arbitrary small family $\{ Y_\lambda \}_{\lambda \in \Lambda}$ in $\cT_1$, full faithfulness and coproduct-preservation of $F$ together with compactness of $C$ in $\cT_2$ yield
\[
  \Hom_{\cT_1}\!\left(X, \bigoplus_{\lambda} Y_\lambda\right)
  \cong \Hom_{\cT_2}\!\left(C, \bigoplus_{\lambda} F(Y_\lambda)\right)
  \cong \bigoplus_{\lambda} \Hom_{\cT_2}(C, F(Y_\lambda))
  \cong \bigoplus_{\lambda} \Hom_{\cT_1}(X, Y_\lambda).
\]
That puts $X = R(C) \in \cK \cap \cT_1^c$. Conversely, $F$ sends compacts to compacts, so $F(\cK \cap \cT_1^c) \subseteq \cL \cap \cT_2^c$. Hence $\cL \cap \cT_2^c = F(\cK \cap \cT_1^c)$ up to isomorphism, which finishes~(1). Part~(2) then follows from~(1) and $R \circ F \simeq \id_{\cT_1}$.
\end{proof}

\begin{corollary}[Idempotent corners, compact-object embeddings, and acyclic-fiber products]\label{cor:ascent}
\mbox{}
\begin{enumerate}
  \item \emph{(Idempotent corners)} Let $B$ be a unital dg $k$-algebra and $e \in Z^0(B)$ an idempotent ($e^2 = e$, $d(e) = 0$), and put $A = eBe$. If the unrestricted telescope conjecture fails for $D(A)$, then it fails for $D(B)$. Thus, whenever $P \subseteq Q$ is a full subposet of a finite poset $Q$, failure in $D(kP)$ implies failure in $D(kQ)$.
  \item \emph{(Compact-object geometric ascent)} Let $Y$ be a quasi-compact, separated $k$-scheme, let $\cS \subseteq \Perf(Y) = \Dqc(Y)^c$ be a small set of compact objects, and let $\cB$ be the small full dg subcategory on $\cS$ inside a locally small dg enhancement of $D(\Qcoh(Y)) \simeq \Dqc(Y)$ (for example, the dg category of h-injective complexes of quasi-coherent $\cO_Y$-modules, using~\cite[Theorem~3.1.3]{BV03}). Then there is an exact, fully faithful, coproduct-preserving functor $I_{\cB} : D(\cB) \xrightarrow{\sim} \Loc_{\Dqc(Y)}(\cS) \hookrightarrow \Dqc(Y)$ sending the representable generators of $D(\cB)$ to $\cS \subseteq \Dqc(Y)^c$, with coproduct-preserving right adjoint $R_{\cB}$. Hence failure of the unrestricted telescope conjecture for $D(\cB)$ implies failure for $\Dqc(Y)$.
  \item \emph{(Acyclic-fiber product ascent)} Let $X$ and $Z$ be smooth projective $k$-varieties with $\bR\Gamma(Z, \cO_Z) \simeq k$. Then the pullback $p_1^* : \Dqc(X) \to \Dqc(X \times_k Z)$ satisfies the hypotheses of Proposition~\ref{prop:full-embed}; as a consequence, failure of the unrestricted telescope conjecture and any order-embedded family of smashing subcategories within a single compact-object fiber ascend from $\Dqc(X)$ to $\Dqc(X \times_k Z)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) The adjoint pair $F = - \otimes_A^{\bL} eB : D(A) \rightleftarrows D(B) : R = \RHom_B(eB, -)$ is exact, sends $A$ to the direct summand $eB$, has $R(M) = Me$ preserving small coproducts, and has unit $A \to eBe = A$ an isomorphism on the compact generator $A$, hence on all of $D(A)$. Thus $F$ is fully faithful and Proposition~\ref{prop:full-embed} applies. For a full subposet $P \subseteq Q$, set $e = \sum_{p \in P} e_{p,p} \in kQ$.

(2) Let $\cI_Y$ denote the locally small dg category of h-injective complexes of quasi-coherent $\cO_Y$-modules, whose homotopy category is $D(\Qcoh(Y)) \simeq \Dqc(Y)$ by~\cite[Theorem~3.1.3]{BV03}. Choosing an h-injective model for each object of $\cS$ defines a small full dg subcategory $\cB \subset \cI_Y$ on $\cS$. Because every $S \in \cS$ is compact in $\Dqc(Y)$, the restricted Yoneda functor $R_{\cB} : \Dqc(Y) \to D(\cB)$, $M \mapsto (S \mapsto \Hom_{\cI_Y}^\bullet(S, M))$, is exact and preserves arbitrary small coproducts. For a fixed $M \in \Dqc(Y)$, the class of objects $N \in \Dqc(Y)$ such that
\[
  \Hom_{\Dqc(Y)}(N, M[j]) \longrightarrow \Hom_{D(\cB)}(R_{\cB}(N), R_{\cB}(M)[j])
\]
is bijective for all $j \in \bZ$ is a localizing subcategory containing $\cS$ (by the dg Yoneda lemma, since $R_{\cB}(S) = \cB(-, S)$), and therefore contains $\Loc_{\Dqc(Y)}(\cS)$. Hence $R_{\cB}|_{\Loc_{\Dqc(Y)}(\cS)}$ is fully faithful, and its essential image is a localizing subcategory containing all representables, so it equals $D(\cB)$. Composing a quasi-inverse $D(\cB) \xrightarrow{\sim} \Loc_{\Dqc(Y)}(\cS)$ with the inclusion into $\Dqc(Y)$ yields a left adjoint $I_{\cB}$ to $R_{\cB}$, and the claim follows from Proposition~\ref{prop:full-embed}.

(3) Since $p_1 : X \times_k Z \to X$ is flat and projective, $p_1^*$ is exact, preserves small coproducts, and sends $\Perf(X)$ into $\Perf(X \times_k Z)$. The projection formula and flat base change give $\bR p_{1*}(p_1^* \cF) \cong \cF \otimes_{\cO_X}^{\bL} \bR p_{1*}(\cO_{X \times_k Z}) \cong \cF \otimes_k \bR\Gamma(Z, \cO_Z) \cong \cF$, so $p_1^*$ is fully faithful and Proposition~\ref{prop:full-embed} applies.
\end{proof}

\section{Word-Hyperbolic Virtually Compact Special Groups of Cohomological Dimension Two}\label{sec:groups}

This section proves Theorem~\ref{thm:groups}.

\subsection{The Explicit \texorpdfstring{$C'(1/6)$}{C'(1/6)} Ascending HNN Group \texorpdfstring{$G$}{G}}\label{subsec:hnn}

Let $F = \langle a, b \rangle$ be the free group of rank $2$. For each integer $j \in \{0, 1, \dots, 199\}$, define
\[
  p_j = 1000 + 2j, \qquad q_j = 1001 + 2j, \qquad w_j = a^{p_j} b^{q_j} a^{-p_j} b^{-q_j} \in [F, F].
\]
Notice that the $400$ integers $p_0, q_0, \dots, p_{199}, q_{199}$ are pairwise distinct and run from $1000$ to $1399$. Put
\[
  A = w_0 w_1 \cdots w_{99}, \qquad B = w_{100} w_{101} \cdots w_{199},
\]
and define a group endomorphism $\varphi : F \to [F, F]$ by $\varphi(a) = A$ and $\varphi(b) = B$. Form the ascending HNN presentation
\begin{equation}\label{eq:G-pres}
  G = \langle a, b, t \mid t a t^{-1} A^{-1} = 1,\ t b t^{-1} B^{-1} = 1 \rangle.
\end{equation}

\begin{proposition}[Properties of $G$ and its acyclic kernel]\label{prop:G-props}
\mbox{}
\begin{enumerate}
  \item The endomorphism $\varphi : F \to [F, F]$ is injective.
  \item The presentation~\eqref{eq:G-pres} of $G$ satisfies the classical small-cancellation condition $C'(1/6)$. Consequently, $G$ is torsion-free, word-hyperbolic, and virtually compact special.
  \item The presentation $2$-complex $X_G$ is aspherical, so $X_G \simeq BG$ is a finite two-dimensional classifying space and $\cd_{\bZ}(G) = 2$.
  \item The kernel $N = \ker(G \to \bZ)$ of the homomorphism sending $a, b \mapsto 0$ and $t \mapsto 1$ is the increasing union $N = \bigcup_{i \ge 0} t^{-i} F t^i$, is nontrivial, and is integrally acyclic: $\widetilde{H}_*(N; \bZ) = 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Inspect the two boundary runs of each factor:
\begin{align*}
  A &= a^{1000} \cdots b^{-1199}, &
  B &= a^{1200} \cdots b^{-1399}, \\
  A^{-1} &= b^{1199} \cdots a^{-1000}, &
  B^{-1} &= b^{1399} \cdots a^{-1200}.
\end{align*}
Take any nonempty freely reduced word $W$ in $\{A, A^{-1}, B, B^{-1}\}$. Two consecutive factors of the same sign put $b^{-\bullet}$ against $a^{+\bullet}$ or $a^{-\bullet}$ against $b^{+\bullet}$, with no cancellation at all. Between opposite-sign neighbors $AB^{-1}, BA^{-1}, A^{-1}B, B^{-1}A$, the strict inequalities $1199 < 1399$ and $1000 < 1200$ ensure that the longer end run survives. At most one end run cancels on either side of any factor, so at least $398$ interior runs survive per factor. In particular $W \neq 1$ in $F$, and $\varphi$ is injective.

(2) The symmetrized relators are the four oriented cyclic words $t a t^{-1} A^{-1}$, $A t a^{-1} t^{-1}$, $t b t^{-1} B^{-1}$, and $B t b^{-1} t^{-1}$. All four are cyclically reduced, and none can be a proper power because $t$ occurs once with exponent $+1$. Each splits into a length-$3$ connector $t c t^{-1}$, whose center letter $c \in \{a, a^{-1}, b, b^{-1}\}$ identifies the oriented relator, followed by a long word $L \in \{A, A^{-1}, B, B^{-1}\}$.

Write \emph{run} for a maximal nonempty power of a single signed letter inside a long word; every run has length at most $1399$. Any subword $v$ of a long word with $|v| > 4 \cdot 1399$ crosses at least $5$ consecutive runs, and trimming its two boundary runs leaves $3$ complete consecutive runs. That triple determines both the oriented long word and its exact starting index. Indeed, each absolute run length in $\{1000, \dots, 1399\}$ belongs to a unique block $j \in \{0, \dots, 199\}$. Stepping across a block boundary raises $j$ in $A, B$ and lowers $j$ in $A^{-1}, B^{-1}$, so orientation is fixed. Inside one block $w_j$ or $w_j^{-1}$, the signed-letter triples are $(a, b, a^{-1})$ or $(b, a^{-1}, b^{-1})$ in $w_j$, compared with $(b, a, b^{-1})$ or $(a, b^{-1}, a^{-1})$ in $w_j^{-1}$; these two pairs are disjoint. With orientation fixed, every signed run length appears once among forward words and once among inverse words, so the starting index is unique.

Now suppose two distinct cyclic shifts of oriented relators share a prefix $u$ of length $|u| > 4 \cdot 1399 + 4 = 5600$. No whole connector $t c t^{-1}$ can lie inside $u$, since its middle letter determines both the oriented relator and its sole connector; connector letters can occupy only the first $2$ or last $2$ positions of $u$. Removing those $4$ outer letters leaves a common subword $u'$ of length $|u| - 4 > 4 \cdot 1399$ inside long words of both shifts. By run-triple uniqueness, both shifts start at the same oriented slot, a contradiction. The relators satisfy
\[
  |t a t^{-1} A^{-1}| = 439{,}803, \qquad
  |t b t^{-1} B^{-1}| = 519{,}803, \qquad
  439{,}803 > 400 \cdot 1000 + 3 = 400{,}003 > 6 \cdot 5600,
\]
which confirms $C'(1/6)$.

Standard small-cancellation theory shows that any finite $C'(1/6)$ presentation without proper-power relators defines a torsion-free word-hyperbolic group; see Lyndon--Schupp~\cite[Chapter~V]{LS77} for torsion-freeness and Greendlinger's Dehn presentation, and Bridson--Haefliger~\cite[Part~III.$\Gamma$, \S2]{BH99} for Dehn presentations and word-hyperbolicity. Wise~\cite[Theorem~1.2]{Wis04} supplies a proper cocompact action of $G$ on a $\mathrm{CAT}(0)$ cube complex, and Agol~\cite[Theorem~1.1]{Ago13} then implies that $G$ is virtually compact special.

(3) and (4) The presentation $2$-complex $X_G$ is the mapping torus of the cellular map $f_\varphi : R_2 \to R_2$ on the $2$-petal rose reading $A$ and $B$. The infinite cyclic cover $\widetilde{X}_G$ for $N = \ker(G \to \bZ)$ is the bi-infinite mapping telescope of $f_\varphi$. Any compact subset of $\widetilde{X}_G$, and in particular any image of $S^m \to \widetilde{X}_G$ for $m \ge 2$, lies inside a finite subtelescope, which deformation retracts onto its terminal rose $R_2$. Therefore $\pi_m(\widetilde{X}_G) = 0$ and $\pi_m(X_G) = 0$ for all $m \ge 2$. Hence $X_G \simeq BG$ and $\cd_{\bZ}(G) \le 2$.

Since $\varphi$ is injective, $\pi_1(\widetilde{X}_G) = N$ equals the increasing union $\bigcup_{i \ge 0} t^{-i} F t^i$ with $t F t^{-1} = \varphi(F) \subseteq F$, which is nontrivial and torsion-free. Homology commutes with directed colimits, and $(f_\varphi)_* : H_1(R_2; \bZ) \to H_1(R_2; \bZ)$ vanishes because $\varphi(F) \subseteq [F, F]$. Thus
\[
  \widetilde{H}_*(N; \bZ) = \varinjlim \widetilde{H}_*(R_2; \bZ) = 0.
\]
Moreover, $G$ cannot be free, since it contains the rank-$2$ free subgroup $F$ while $G^{\mathrm{ab}} \cong \bZ$ has rank $1$. By Stallings--Swan~\cite{Sta68,Swa69}, $\cd_{\bZ}(G) = 2$.
\end{proof}

\begin{remark}
To see the positive boundary in Theorem~\ref{thm:groups}(1), suppose $\cd_{\bZ}(H) \le 1$. Then $H$ is free by Stallings--Swan~\cite{Sta68,Swa69}, so $k$ has a length-$1$ free $kH$-resolution. Tensoring over $k$ with any right $kH$-module $M$ under the diagonal action gives a length-$1$ projective $kH$-resolution of $M$, since $m \otimes h \mapsto m h^{-1} \otimes h$ identifies $M \otimes_k kH \cong M_{\mathrm{triv}} \otimes_k kH$ as a free right $kH$-module. Hence $kH$ is hereditary, and Krause--\v{S}\v{t}ov\'{\i}\v{c}ek~\cite[Theorem~A]{KS10} gives the telescope conjecture for $D(kH)$.
\end{remark}

\subsection{The Homological Epimorphism \texorpdfstring{$kG \to k\bZ$}{kG -> kZ}}\label{subsec:hom-epi}

Fix an arbitrary field $k$, and set $R = kG$, $S = k\bZ = k[t, t^{-1}]$, and $f : R \to S$ the canonical $k$-algebra surjection killing $N = \ker(G \to \bZ)$.

\begin{lemma}[Smashing kernel of $f : kG \to k\bZ$; cf.\ Chuang--Lazarev~{\cite[\S6]{CL20}}]\label{lem:hom-epi}
The homomorphism $f : R \to S$ is a homological epimorphism: the multiplication map $S \otimes_R^{\bL} S \to S$ is a quasi-isomorphism. Consequently, $\cK = \ker(- \otimes_R^{\bL} S) \subseteq D(R)$ is a smashing localizing subcategory containing $C = \cone(f : R \to S)$.
\end{lemma}

\begin{proof}
As a right $R$-module, $S \cong k \otimes_{kN} kG$ is induced from the trivial right $kN$-module $k$. Since $kG$ is free as a left $kN$-module, Shapiro's lemma and the universal coefficient theorem give, for every $i \ge 0$,
\[
  \Tor_i^R(S, S) \cong \Tor_i^{kN}(k, S) \cong H_i(N; k) \otimes_k S.
\]
Because $\widetilde{H}_*(N; \bZ) = 0$ by Proposition~\ref{prop:G-props}(4), the universal coefficient theorem gives $H_0(N; k) = k$ and $H_i(N; k) = 0$ for all $i \ge 1$. Thus $\Tor_i^R(S, S) = 0$ for $i \ge 1$ and $S \otimes_R S \xrightarrow{\sim} S$, so $f$ is a homological epimorphism. By Krause~\cite[Theorem~14.5]{Kra05}, $- \otimes_R^{\bL} S : D(R) \to D(S)$ is a smashing localization functor, so its kernel $\cK$ is smashing. Applying $- \otimes_R^{\bL} S$ to the exact triangle $R \xrightarrow{f} S \to C \to R[1]$ yields the quasi-isomorphism $S \xrightarrow{\sim} S \otimes_R^{\bL} S$, hence $C \otimes_R^{\bL} S = 0$, so $C \in \cK$.
\end{proof}

\subsection{Finite-Window Ore Rank-Quotient Detector}

Following the homological-epimorphism detection architecture of Keller~\cite{Kel94} and Enomoto~\cite[\S\S1 and~4]{Eno26} (in which a smashing kernel of a homological epimorphism to a Laurent ring is separated from perfect complexes by a detector module inverting a killed generator), this subsection constructs a unital $k$-algebra homomorphism $\psi : R \to \cQ$ over every field $k$ (without characteristic restrictions or cardinal enumerations) into a finite-window Ore-division-ring rank-quotient algebra $\cQ$ such that $\psi(a - 1)$ is invertible in $\cQ$ and every square matrix over $R$ whose image under $f$ is invertible over $S$ maps to an invertible matrix over $\cQ$.

\begin{lemma}[Nilpotent quotients, Ore fraction rings, and augmentation rank]\label{lem:ore-rank}
\mbox{}
\begin{enumerate}
  \item For each integer $m \ge 1$, there exists a surjective homomorphism $\pi_m : F \twoheadrightarrow H_m$ onto a group $H_m$ admitting a finite central series
  \[
    1 = H_m^{(0)} \triangleleft H_m^{(1)} \triangleleft \cdots \triangleleft H_m^{(s)} = H_m
  \]
  with every quotient $H_m^{(r)} / H_m^{(r-1)} \cong \bZ$, such that $\pi_m(\varphi^i(a)) \neq 1$ for all $0 \le i \le 2m$.
  \item For every group $H$ admitting a finite central series with infinite cyclic quotients and every field $k$, the group algebra $kH$ is a two-sided Ore domain with division ring of fractions $D(H)$.
  \item For every such group $H$, every $r, s \ge 1$, and every matrix $M \in M_{r \times s}(kH)$,
  \[
    \rank_{D(H)}(M) \ge \rank_k(\aug(M)),
  \]
  where $\aug : kH \to k$ is the augmentation homomorphism sending every $h \in H$ to $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Embed $F$ into the units of $\bZ\langle\langle X, Y \rangle\rangle$ via Magnus's map:
\[
  a \mapsto 1 + X, \qquad
  b \mapsto 1 + Y, \qquad
  a^{-1} \mapsto \sum_{r \ge 0} (-1)^r X^r, \qquad
  b^{-1} \mapsto \sum_{r \ge 0} (-1)^r Y^r.
\]
A nonempty freely reduced word $w = c_1^{e_1} c_2^{e_2} \cdots c_s^{e_s}$ ($c_j \in \{a, b\}$, $c_j \neq c_{j+1}$, $e_j \in \bZ \setminus \{0\}$) goes to $\prod_{j=1}^s (1 + Z_j)^{e_j}$, where $Z_j \in \{X, Y\}$ strictly alternates. Look at the coefficient of the monomial $Z_1 Z_2 \cdots Z_s$. Taking degree $\ge 2$ from any factor produces a square $Z_j^2$, while skipping a factor drops the total degree below $s$. The coefficient of $Z_1 Z_2 \cdots Z_s$ must equal $\prod_{j=1}^s e_j \neq 0$.

Choose an integer $N_m$ strictly larger than the run count of $\varphi^i(a)$ for every $0 \le i \le 2m$. Let $U_{N_m}$ be the unit group in $\bZ\langle\langle X, Y \rangle\rangle / (X, Y)^{N_m + 1}$ congruent to $1$ modulo $(X, Y)$, and let $H_m$ be the image of $F$ inside $U_{N_m}$. By the monomial calculation above, $\pi_m(\varphi^i(a)) \neq 1$ for all $0 \le i \le 2m$. Filtering $U_{N_m}$ by powers $(X, Y)^r$ ($1 \le r \le N_m + 1$) produces a finite central series with finitely generated free abelian quotients. Intersect with $H_m$ and refine the quotients by dropping trivial steps; this yields a finite central series with infinite cyclic factors.

(2) Induct on $s$. When $s = 0$, $kH = k$ is a field. For $s \ge 1$, put $H' = H^{(s-1)}$ and pick $t_0 \in H$ lifting a generator of $H/H' \cong \bZ$, so that
\[
  kH = (kH')[t_0, t_0^{-1}; \sigma], \qquad \sigma(x) = t_0 x t_0^{-1}.
\]
Inductively, $kH'$ is a two-sided Ore domain with division ring of fractions $D(H')$, and $\sigma$ extends uniquely to an automorphism of $D(H')$. Looking at top-degree terms shows $kH$ has no zero divisors.

In $D(H')[t_0, t_0^{-1}; \sigma]$, clear negative powers of $t_0$ and apply Euclidean division to obtain common left and right multiples for any nonzero pair. Given nonzero $\alpha, \beta \in kH$, choose nonzero $x, y \in D(H')[t_0, t_0^{-1}; \sigma]$ with $\alpha x = \beta y \neq 0$, written with $D(H')$-coefficients to the right of powers of $t_0$. By the right Ore property in $kH'$, those finitely many coefficients admit a common right denominator $b \in kH' \setminus \{0\}$. Then $xb, yb \in kH$ satisfy $\alpha(xb) = \beta(yb) \neq 0$. Left common multiples work identically, so $kH$ is a two-sided Ore domain.

(3) Passing to an invertible square minor of $\aug(M)$, it suffices to prove that any $M \in M_n(kH)$ with $\aug(M) \in \GL_n(k)$ has trivial right kernel over $D(H)$. Induct on $s$; for $s = 0$, $M = \aug(M)$ and the claim is immediate. For $s \ge 1$, assume $Mv = 0$ for some nonzero column $v \in D(H)^n$. Clearing right denominators in $kH$ produces a nonzero column $w \in (kH)^n$ with $Mw = 0$.

Write $\langle z \rangle = H^{(1)} \le Z(H)$. Then $z - 1$ lies in the center of $kH$, and $\overline{H} = H/\langle z \rangle$ admits a central series of length $s - 1$ with infinite cyclic quotients. A transversal $T$ of $\langle z \rangle$ in $H$ yields
\[
  kH = \bigoplus_{g \in T} g \cdot k[z, z^{-1}], \qquad \bigcap_{e \ge 1} (z - 1)^e kH = 0.
\]
Let $e \ge 0$ be the largest integer for which $w = (z - 1)^e w'$ with $w' \in (kH)^n \setminus (z - 1)(kH)^n$. Since $z - 1$ is central in the domain $kH$, $(z - 1)^e Mw' = 0$ forces $Mw' = 0$. Reducing modulo $(z - 1)kH = \ker(kH \twoheadrightarrow k\overline{H})$ gives $\overline{M}\,\overline{w}' = 0$ with $\overline{w}' \neq 0$ in $(k\overline{H})^n$ and $\aug(\overline{M}) = \aug(M) \in \GL_n(k)$. This contradicts the induction hypothesis.
\end{proof}

\begin{proposition}[Finite-window rank-quotient algebra $\cQ$ and matrix invertibility]\label{prop:detector}
For each $m \ge 1$, set $D_m = D(H_m)$ and $l_m = 2m + 1$. Index the rows and columns of $M_{l_m}(D_m)$ by $\{-m, -m+1, \dots, m\}$, acting on the right $D_m$-vector space of columns $D_m^{l_m}$. Define the rank-zero ideal
\[
  \cI = \left\{ (X_m)_{m \ge 1} \in \prod_{m \ge 1} M_{l_m}(D_m) : \lim_{m \to \infty} \frac{\rank_{D_m}(X_m)}{l_m} = 0 \right\},
  \qquad
  \cQ = \left(\prod_{m \ge 1} M_{l_m}(D_m)\right) / \cI.
\]
Define matrices $T_m, T'_m \in M_{l_m}(D_m)$ by $T_m e_j = e_{j+1}$ ($-m \le j \le m - 1$), $T_m e_m = 0$, $T'_m e_j = e_{j-1}$ ($-m + 1 \le j \le m$), $T'_m e_{-m} = 0$, and for each $u \in F$ define the invertible diagonal matrix $L_m(u) \in M_{l_m}(D_m)$ by
\[
  L_m(u)_{j, j} = \pi_m(\varphi^{m - j}(u)) \qquad (-m \le j \le m), \qquad L_m(u)_{i, j} = 0 \quad (i \neq j).
\]
Then:
\begin{enumerate}
  \item $\cI$ is a proper two-sided ideal of $\prod_m M_{l_m}(D_m)$, so $\cQ$ is a nonzero unital $k$-algebra.
  \item Assigning $a \mapsto (L_m(a))_m$, $b \mapsto (L_m(b))_m$, and $t \mapsto (T_m)_m$ (with $t^{-1} \mapsto (T'_m)_m$) defines a unital $k$-algebra homomorphism $\psi : R = kG \to \cQ$.
  \item $\psi(a - 1)$ is invertible in $\cQ$.
  \item For every $r \ge 1$ and every matrix $P \in M_r(R)$ such that $f(P) \in \GL_r(S)$, the image $\psi(P) \in M_r(\cQ)$ is invertible in $M_r(\cQ)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Subadditivity $\rank(X + Y) \le \rank(X) + \rank(Y)$ and the product bound $\rank(XY) \le \min(\rank(X), \rank(Y))$ show that $\cI$ is a two-sided ideal. Since $\rank_{D_m}(I_{l_m}) / l_m = 1 \not\to 0$, one has $1_{\cQ} \neq 0$.

(2) Both $T_m T'_m - I_{l_m}$ and $T'_m T_m - I_{l_m}$ have rank $1$, so $(T_m)_m$ is invertible in $\cQ$ with inverse $(T'_m)_m$. Since $\pi_m$ and $\varphi^{m-j}$ are group homomorphisms, $u \mapsto L_m(u)$ is a group homomorphism $F \to \GL_{l_m}(D_m)$. For $u \in F$ and $-m + 1 \le j \le m$,
\begin{align*}
  (T_m L_m(u) T'_m) e_j
  &= T_m L_m(u) e_{j-1}
   = T_m \bigl( e_{j-1} \cdot \pi_m(\varphi^{m - (j - 1)}(u)) \bigr) \\
  &= e_j \cdot \pi_m(\varphi^{m - j}(\varphi(u)))
   = L_m(\varphi(u)) e_j.
\end{align*}
Thus $T_m L_m(u) T'_m - L_m(\varphi(u))$ vanishes on all columns $j \ge -m + 1$, so it has rank at most $1$. That gives $\psi(t) \psi(u) \psi(t)^{-1} = \psi(\varphi(u))$ in $\cQ$ for $u \in \{a, b\}$. Hence $\psi$ induces a group homomorphism $G \to \cQ^\times$ and a unital $k$-algebra map $\psi : R \to \cQ$.

(3) Fix $m \ge 1$ and $j \in \{-m, \dots, m\}$. The index $i = m - j$ lies in $\{0, 1, \dots, 2m\}$, so $\pi_m(\varphi^i(a)) \neq 1$ in $H_m$ by Lemma~\ref{lem:ore-rank}(1). Every diagonal entry $\pi_m(\varphi^{m-j}(a)) - 1$ of $L_m(a) - I_{l_m}$ is nonzero in $kH_m \subseteq D_m$. Thus $L_m(a) - I_{l_m} \in \GL_{l_m}(D_m)$ for every $m$, and $\psi(a - 1)$ is invertible in $\cQ$.

(4) Fix $r \ge 1$ and identify $M_r\bigl(\prod_m M_{l_m}(D_m)\bigr) \cong \prod_m M_{r l_m}(D_m)$. A sequence $(Y_m)_m$ belongs to $M_r(\cI)$ if and only if $\rank_{D_m}(Y_m) / l_m \to 0$, because each block rank is bounded above by the total rank and the total rank is bounded above by the sum of the $r^2$ block ranks. Over any division ring $D$, an $n \times n$ matrix $Y$ of rank $h$ satisfies $U Y V = \diag(I_h, 0)$ for some $U, V \in \GL_n(D)$. Setting $Z = V \diag(I_h, 0) U$ gives $\rank(YZ - I_n) = \rank(ZY - I_n) = n - h$. Therefore $(P_m)_m \in \prod_m M_{r l_m}(D_m)$ represents a unit of $M_r(\cQ)$ whenever $(r l_m - \rank_{D_m}(P_m)) / l_m \to 0$.

Now take $P \in M_r(R)$ with $f(P) \in \GL_r(S)$. Write each entry of $P$ as a finite $k$-linear combination of words in $\{a^{\pm 1}, b^{\pm 1}, t^{\pm 1}\}$. Evaluating on $L_m(a)^{\pm 1}, L_m(b)^{\pm 1}, T_m, T'_m$ produces a matrix $P_m \in M_{r l_m}(kH_m)$ representing $\psi(P)$ at index $m$. Likewise, write each entry of $f(P)^{-1} \in M_r(k[t, t^{-1}])$ as a Laurent polynomial in $t, t^{-1}$ and evaluate on $T_m, T'_m$ to get $W_m \in M_{r l_m}(k)$. Let $b_1$ be the maximum word length in $P$, $b_2$ the maximum absolute $t$-exponent in $f(P)^{-1}$, and $b = b_1 + b_2$.

Under $\aug : kH_m \to k$, every $L_m(u)$ becomes $I_{l_m}$, stripping all $F$-letters from $\aug(P_m)$. Take any standard basis vector of $k^{r l_m}$ whose coordinate index satisfies $|j| \le m - b$. Every intermediate shift index in $\aug(P_m) W_m$ remains inside $[-m, m]$, so on these columns $\aug(P_m) W_m$ matches the bilateral Laurent product $f(P) f(P)^{-1} = I_r$ and fixes the basis vector. Thus $\aug(P_m) W_m$ fixes at least $r(l_m - 2b)$ basis vectors, which gives $\rank_k(\aug(P_m)) \ge r l_m - 2br$. By Lemma~\ref{lem:ore-rank}(3),
\[
  \rank_{D_m}(P_m) \ge \rank_k(\aug(P_m)) \ge r l_m - 2br.
\]
Since $2br / l_m \to 0$ as $m \to \infty$, $\psi(P)$ is invertible in $M_r(\cQ)$.
\end{proof}

\subsection{Completion of the Proof of \texorpdfstring{Theorem~\ref{thm:groups}}{Theorem 1.3}}\label{subsec:thm-groups-proof}

\begin{proof}[Proof of Theorem~\ref{thm:groups}]
The remark following Proposition~\ref{prop:G-props} already established~(1). For~(2), view $U = \cQ$ as a left $R$-module along $\psi : R \to \cQ$.

Take any $P \in \cK \cap \per(R)$. Being compact in $D(R)$, $P$ may be replaced by a quasi-isomorphic bounded complex of finitely generated projective right $R$-modules, still written $P$. Membership in $\cK$ makes the bounded projective $S$-complex $P \otimes_R S$ acyclic, and downward induction from its highest degree produces a contracting homotopy $\bar{h}^n : (P \otimes_R S)^n \to (P \otimes_R S)^{n-1}$ satisfying
\[
  \bar{d}\bar{h} + \bar{h}\bar{d} = \id_{P \otimes_R S}.
\]
Projectivity of each $P^n$ over $R$ and surjectivity of $P^{n-1} \twoheadrightarrow (P \otimes_R S)^{n-1}$ lift each $\bar{h}^n$ to an $R$-linear map $h^n : P^n \to P^{n-1}$. The endomorphism $\eta = dh + hd : P \to P$ is null-homotopic and satisfies $\eta \otimes_R S = \id_{P \otimes_R S}$.

Choose a finitely generated projective right $R$-module $Q^n$ for each $n$ with $P^n \oplus Q^n \cong R^{r_n}$, and write $M_n \in M_{r_n}(R)$ for the matrix of $\eta^n \oplus \id_{Q^n}$ on $R^{r_n}$. Then $f(M_n)$ represents $(\eta^n \otimes_R S) \oplus \id_{Q^n \otimes_R S} = \id_{S^{r_n}}$, so
\[
  f(M_n) \in \GL_{r_n}(S) \implies \psi(M_n) \in \GL_{r_n}(\cQ)
\]
by Proposition~\ref{prop:detector}(4). Hence $(\eta^n \otimes_R U) \oplus \id_{Q^n \otimes_R U}$ is invertible, and its direct summand $\eta \otimes_R U$ is an isomorphism too. Because $\eta \otimes_R U$ is null-homotopic via $h \otimes_R U$, $\id_{P \otimes_R U}$ is null-homotopic; therefore $P \otimes_R^{\bL} U \simeq P \otimes_R U \simeq 0$.

This puts $\cK \cap \per(R)$ inside $\ker(- \otimes_R^{\bL} U)$. Exactness and coproduct-preservation of $- \otimes_R^{\bL} U : D(R) \to D(k)$ make its kernel localizing, so it contains $\Loc_{D(R)}(\cK \cap \per(R))$. By contrast, $S \otimes_R U = 0$: given $s \in S$ and $u \in U$, Proposition~\ref{prop:detector}(3) writes $u = \psi(a - 1) v$ for some $v \in U$, whence $s \otimes u = s \cdot f(a - 1) \otimes v = 0$. Applying $- \otimes_R^{\bL} U$ to the triangle $R \xrightarrow{f} S \to C \to R[1]$ gives an exact sequence
\[
  H^{-1}(C \otimes_R^{\bL} U) \longrightarrow H^0(R \otimes_R^{\bL} U) \longrightarrow H^0(S \otimes_R^{\bL} U),
\]
which simplifies to $H^{-1}(C \otimes_R^{\bL} U) \to U \to S \otimes_R U = 0$. Since $U = \cQ \neq 0$ by Proposition~\ref{prop:detector}(1), $H^{-1}(C \otimes_R^{\bL} U)$ cannot vanish. Therefore $C \otimes_R^{\bL} U \neq 0$, and $C \in \cK \setminus \Loc_{D(R)}(\cK \cap \per(R))$.
\end{proof}

\begin{remark}
Only injectivity of $\varphi : F \hookrightarrow [F, F]$ enters Sections~\ref{subsec:hom-epi}--\ref{subsec:thm-groups-proof}: it yields both integral acyclicity of $N = \bigcup_{i \ge 0} t^{-i} F t^i$ and residual torsion-free nilpotence of $F$ (Lemma~\ref{lem:ore-rank}(1)). The unrestricted telescope conjecture therefore fails over every field $k$ for the group algebra of any ascending HNN extension of $F_2$ along an injective map $\varphi : F_2 \hookrightarrow [F_2, F_2]$. The specific $C'(1/6)$ words $A, B$ from Section~\ref{subsec:hnn} are needed only to make $G$ word-hyperbolic and virtually compact special.
\end{remark}

\section{Finite Simplicial Face Posets and Boolean Lattices}\label{sec:posets}

This section proves Theorem~\ref{thm:posets}. For a finite poset $(P, \le)$, the \emph{incidence algebra} $kP$ is the finite-dimensional associative unital $k$-algebra with $k$-basis $\{ e_{\sigma,\tau} : \sigma, \tau \in P,\ \sigma \le \tau \}$ and multiplication $e_{\sigma,\tau} e_{\sigma',\tau'} = \delta_{\tau,\sigma'} e_{\sigma,\tau'}$. Write $e_\sigma = e_{\sigma,\sigma}$ for the primitive orthogonal idempotents ($\sum_{\sigma \in P} e_\sigma = 1$). Under this convention, a right $kP$-module $M$ corresponds to a covariant functor $P \to \Mod(k)$ sending $\sigma \mapsto M e_\sigma$ and $(\sigma \le \tau)$ to right multiplication by $e_{\sigma,\tau}$.

\begin{lemma}[Normalized strict-chain bar resolution and global dimension]\label{lem:bar-res}
Let $P$ be a finite poset in which every strictly increasing chain $\sigma_0 < \sigma_1 < \dots < \sigma_r$ has length $r \le n$. Then $kP$ admits an explicit projective $(kP, kP)$-bimodule resolution of length at most $n$:
\[
  0 \longrightarrow B_n \xrightarrow{\ \partial_n\ } B_{n-1} \xrightarrow{\ \partial_{n-1}\ } \cdots \xrightarrow{\ \partial_1\ } B_0 \xrightarrow{\ \varepsilon\ } kP \longrightarrow 0,
\]
where
\[
  B_r = \bigoplus_{\sigma_0 < \sigma_1 < \dots < \sigma_r} kP e_{\sigma_0} \otimes_k e_{\sigma_r} kP \qquad (0 \le r \le n),
\]
with augmentation $\varepsilon(a e_{\sigma_0} \otimes e_{\sigma_0} b) = a e_{\sigma_0} b$ and bimodule differential sending the generator $[\sigma_0 < \dots < \sigma_r] := e_{\sigma_0} \otimes e_{\sigma_r}$ to
\begin{align*}
  \partial_r([\sigma_0 < \dots < \sigma_r])
  &= e_{\sigma_0,\sigma_1}[\sigma_1 < \dots < \sigma_r]
   + \sum_{j=1}^{r-1} (-1)^j [\sigma_0 < \dots < \widehat{\sigma_j} < \dots < \sigma_r] \\
  &\quad + (-1)^r [\sigma_0 < \dots < \sigma_{r-1}] e_{\sigma_{r-1},\sigma_r}.
\end{align*}
This resolution is split exact as a complex of left $kP$-modules, so $\gldim(kP) \le n$.
\end{lemma}

\begin{proof}
Every term $kP e_{\sigma_0} \otimes_k e_{\sigma_r} kP$ splits off as a direct summand of $kP \otimes_k kP$ and is therefore a projective $(kP, kP)$-bimodule. Alternating signs give $\varepsilon \partial_1 = 0$ and $\partial_{r-1} \partial_r = 0$ directly. Fix $\beta \in P$ and multiply on the right by $e_\beta$:
\[
  B_r e_\beta = \bigoplus_{\sigma_0 < \dots < \sigma_r \le \beta} kP e_{\sigma_0} \otimes_k k \cdot e_{\sigma_r,\beta}.
\]
Set $h'_{-1} : (kP)e_\beta \to B_0 e_\beta$ by $h'_{-1}(a e_\beta) = a e_\beta \otimes e_{\beta,\beta}$, and for $r \ge 0$ define left $kP$-linear maps $h'_r : B_r e_\beta \to B_{r+1} e_\beta$ by
\[
  h'_r(a e_{\sigma_0} \otimes e_{\sigma_r,\beta}) =
  \begin{cases}
    (-1)^{r+1} \, a e_{\sigma_0} \otimes e_{\beta,\beta} \text{ in the } (\sigma_0 < \dots < \sigma_r < \beta)\text{-summand} & \text{if } \sigma_r < \beta, \\
    0 & \text{if } \sigma_r = \beta.
  \end{cases}
\]
A routine check confirms $\varepsilon h'_{-1} = \id$, $\partial_1 h'_0 + h'_{-1}\varepsilon = \id$, and $\partial_{r+1} h'_r + h'_{r-1}\partial_r = \id$ for $r \ge 1$. Summing over $\beta \in P$ makes $B_\bullet \to kP$ split exact over left $kP$. Tensoring any right $kP$-module $M$ with $B_\bullet$ keeps exactness intact, with projective right $kP$-module terms $M e_{\sigma_0} \otimes_k e_{\sigma_r} kP$, so $\gldim(kP) \le n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:posets}]
Part~(1) is Krause--\v{S}\v{t}ov\'{\i}\v{c}ek~\cite[Theorem~A]{KS10}.

For~(2), consider the rose mapping torus $X_G \simeq BG$ of Proposition~\ref{prop:G-props}(3), whose two $2$-cells attach along the reduced loops $t a t^{-1} A^{-1}$ and $t b t^{-1} B^{-1}$. Subdividing each $1$-cell into three segments ensures that each attaching polygon has distinct consecutive vertices and no self-adjacent edges, and coning each $2$-cell from its center gives a finite regular CW-complex whose closed $2$-cells are embedded triangles with three distinct vertices. Its first barycentric subdivision is a finite abstract $2$-dimensional simplicial complex, and a second barycentric subdivision yields a finite $2$-dimensional simplicial complex $\Sigma$ with $|\Sigma| \cong X_G \simeq BG$ whose vertex set partitions into three color classes $V(\Sigma) = C_0 \sqcup C_1 \sqcup C_2$ according to the dimensions $0, 1, 2$ of the simplices of the first subdivision. Every nonempty simplex $\sigma \in P = \cF(\Sigma)$ is a strictly increasing chain of simplices of distinct dimensions and thus meets each color class at most once; since every strictly increasing chain in $P$ has length at most $\dim(\Sigma) = 2$, Lemma~\ref{lem:bar-res} gives $\gldim(kP) \le 2$.

Let $\pi : \widetilde{\Sigma} \to \Sigma$ be the universal simplicial cover with deck group $G = \pi_1(|\Sigma|, v_0)$ acting freely on the left, and set $\widetilde{P} = \cF(\widetilde{\Sigma})$. As $\Sigma$ is aspherical, $|N(\widetilde{P})| \cong |\sd(\widetilde{\Sigma})| \cong |\widetilde{\Sigma}|$ is contractible. For any $\sigma \le \tau$ in $P$ and any lift $\tilde{\tau} \in \pi^{-1}(\tau)$, there is a unique face $\beta_{\sigma,\tau}(\tilde{\tau}) \in \pi^{-1}(\sigma)$ contained in $\tilde{\tau}$; these maps are $G$-equivariant bijections $\beta_{\sigma,\tau} : \pi^{-1}(\tau) \xrightarrow{\sim} \pi^{-1}(\sigma)$ satisfying $\beta_{\sigma,\sigma} = \id$ and $\beta_{\sigma,\rho} = \beta_{\sigma,\tau} \circ \beta_{\tau,\rho}$ for $\sigma \le \tau \le \rho$, so their inverses satisfy $\beta_{\sigma,\rho}^{-1} = \beta_{\tau,\rho}^{-1} \circ \beta_{\sigma,\tau}^{-1}$.

Form the $(kG, kP)$-bimodule $T = k[\widetilde{P}] = \bigoplus_{\sigma \in P} k[\pi^{-1}(\sigma)]$ with left deck action of $G$ and right $kP$-action
\[
  \tilde{\sigma} \cdot e_{\sigma',\tau} =
  \begin{cases}
    \beta_{\sigma,\tau}^{-1}(\tilde{\sigma}) & \text{if } \sigma' = \sigma, \\
    0 & \text{if } \sigma' \neq \sigma
  \end{cases}
  \qquad (\tilde{\sigma} \in \pi^{-1}(\sigma)).
\]
Over left $kG$, $T \cong (kG)^{|P|}$ is finitely generated and free. Set $T^* = \Hom_{kG}(T, kG)$ with $(a \cdot \varphi \cdot g)(x) = \varphi(x \cdot a) g$. For $\tilde{\sigma} \in \pi^{-1}(\sigma)$, let $\delta_{\tilde{\sigma}} \in T^*$ be the unique left $kG$-linear functional vanishing on $\pi^{-1}(\tau)$ for $\tau \neq \sigma$ with $\delta_{\tilde{\sigma}}(g \cdot \tilde{\sigma}) = g$ for all $g \in G$. Then $e_\sigma T^*$ is free of rank $1$ over right $kG$. For $\sigma \le \tau$, $\tilde{\tau} \in \pi^{-1}(\tau)$, and $\tilde{\sigma} \in \pi^{-1}(\sigma)$,
\[
  (e_{\sigma,\tau} \cdot \delta_{\tilde{\tau}})(\tilde{\sigma})
  = \delta_{\tilde{\tau}}(\beta_{\sigma,\tau}^{-1}(\tilde{\sigma}))
  = \delta_{\beta_{\sigma,\tau}(\tilde{\tau})}(\tilde{\sigma}),
  \qquad \text{so } e_{\sigma,\tau} \cdot \delta_{\tilde{\tau}} = \delta_{\beta_{\sigma,\tau}(\tilde{\tau})}.
\]

Because $T$ is finitely generated free over left $kG$, $T^*$ is finitely generated free over right $kG$. Evaluation yields $M \otimes_{kG} T \xrightarrow{\sim} \Hom_{kG}(T^*, M) \simeq \RHom_{kG}(T^*, M)$ as right $kP$-modules for every right $kG$-module $M$. Thus $R = - \otimes_{kG} T : D(kG) \to D(kP)$ is exact, preserves small coproducts, and is right adjoint to
\[
  L = - \otimes_{kP}^{\bL} T^* : D(kP) \longrightarrow D(kG).
\]
As $R$ preserves small coproducts, $L$ sends compact objects to compact objects.

Next verify that the counit $\varepsilon_M : L(R(M)) \to M$ is an isomorphism in $D(kG)$ for all $M \in D(kG)$. Since $L$ and $R$ are exact, preserve small coproducts, and $kG$ generates $D(kG)$ compactly, it is enough to check that $\varepsilon_{kG} : T \otimes_{kP}^{\bL} T^* \to kG$ is a quasi-isomorphism of $k$-complexes. By Lemma~\ref{lem:bar-res}, $B_\bullet \to kP$ is left-split and projective, so $C_\bullet = T \otimes_{kP} B_\bullet \otimes_{kP} T^*$ computes $T \otimes_{kP}^{\bL} T^*$:
\[
  C_r \cong \bigoplus_{\sigma_0 < \dots < \sigma_r} (T e_{\sigma_0}) \otimes_k (e_{\sigma_r} T^*) \qquad (0 \le r \le 2).
\]
The pure tensors $\tilde{\sigma} \otimes \delta_{\tilde{\tau}}$, where $\tilde{\sigma} \in \pi^{-1}(\sigma_0)$ and $\tilde{\tau} \in \pi^{-1}(\sigma_r)$ vary independently (including $r = 0$, where $\sigma_0 = \sigma_r$), form a $k$-basis of $(T e_{\sigma_0}) \otimes_k (e_{\sigma_r} T^*)$. Free and transitive deck action on $\pi^{-1}(\sigma_0)$ attaches a unique $h \in G$ to each basis vector through
\[
  \tilde{\sigma} = h \cdot \beta_{\sigma_0,\sigma_r}(\tilde{\tau}).
\]
The boundary map $\partial_r$ leaves $h$ unchanged in every summand: for $j = 0$, $\tilde{\sigma} \cdot e_{\sigma_0,\sigma_1} = \beta_{\sigma_0,\sigma_1}^{-1}(h \cdot \beta_{\sigma_0,\sigma_r}(\tilde{\tau})) = h \cdot \beta_{\sigma_1,\sigma_r}(\tilde{\tau})$; for $1 \le j \le r - 1$, neither endpoint moves; and for $j = r$, $e_{\sigma_{r-1},\sigma_r} \cdot \delta_{\tilde{\tau}} = \delta_{\beta_{\sigma_{r-1},\sigma_r}(\tilde{\tau})}$ while $\beta_{\sigma_0,\sigma_{r-1}}(\beta_{\sigma_{r-1},\sigma_r}(\tilde{\tau})) = \beta_{\sigma_0,\sigma_r}(\tilde{\tau})$.

This splits $C_\bullet$ over $k$ into summands $C_\bullet = \bigoplus_{h \in G} C_\bullet^{(h)}$. Fix $h \in G$. The assignment sending $\tilde{\sigma} \otimes \delta_{\tilde{\tau}} \in C_r^{(h)}$ to the lifted chain $\tilde{\tau}_0 < \dots < \tilde{\tau}_r$ in $\widetilde{P}$ defined by $\tilde{\tau}_j = \beta_{\sigma_j,\sigma_r}(\tilde{\tau})$ (so $\tilde{\sigma} = h \cdot \tilde{\tau}_0$ and $\tilde{\tau}_r = \tilde{\tau}$) matches $C_\bullet^{(h)}$ with the simplicial chain complex $C_\bullet(N(\widetilde{P}); k)$. In degree $0$, $\varepsilon_{kG}((h \cdot \tilde{\tau}_0) \otimes \delta_{\tilde{\tau}_0}) = \delta_{\tilde{\tau}_0}(h \cdot \tilde{\tau}_0) = h$, which is $h$ times the standard augmentation $C_0(N(\widetilde{P}); k) \to k$. Contractibility of $|N(\widetilde{P})|$ kills $H_i(C_\bullet^{(h)})$ for $i > 0$ and makes $\varepsilon_{kG} : H_0(C_\bullet^{(h)}) \xrightarrow{\sim} k \cdot h$ bijective. Summing over $h \in G$ shows $\varepsilon_{kG}$ is a quasi-isomorphism.

Consequently $R$ is fully faithful and preserves small coproducts, so $L : D(kP) \to D(kG)$ is a compact-preserving smashing localization~\cite[Propositions~4.9.1 and~5.5.1]{Kra10}. Let $\cK \subseteq D(kG)$ be the non-compactly-generated smashing kernel of Theorem~\ref{thm:groups}, with Verdier quotient $Q_{\cK} : D(kG) \to D(kG)/\cK$ and fully faithful coproduct-preserving right adjoint $J_{\cK}$. Define
\[
  \widetilde{\cK} = L^{-1}(\cK) = \ker(Q_{\cK} \circ L) \subseteq D(kP).
\]
Because $R \circ J_{\cK}$ is fully faithful and preserves small coproducts, $\widetilde{\cK}$ is smashing in $D(kP)$. If $\widetilde{\cK} = \Loc_{D(kP)}(\cC)$ for a small set $\cC \subseteq \widetilde{\cK} \cap D(kP)^c$, then compact- and coproduct-preservation of $L$ put $L(\cC) \subseteq \cK \cap D(kG)^c$ and $L(\widetilde{\cK}) \subseteq \Loc_{D(kG)}(L(\cC))$. Every $Y \in \cK$ obeys $R(Y) \in \widetilde{\cK}$ and $L(R(Y)) \cong Y$. Hence $\cK = \Loc_{D(kG)}(L(\cC))$, which contradicts Theorem~\ref{thm:groups}. The unrestricted telescope conjecture therefore fails for $D(kP)$. By Krause--\v{S}\v{t}ov\'{\i}\v{c}ek~\cite[Theorem~A]{KS10}, $\gldim(kP) \ge 2$; together with $\gldim(kP) \le 2$, this yields $\gldim(kP) = 2$.

For~(3), set $m = |V(\Sigma)|$ and fix $N \ge m$. Identifying $V(\Sigma)$ with $\{1, \dots, m\} \subseteq \{1, \dots, N\}$ embeds $P = \cF(\Sigma)$ as a full subposet of $\cB_N = \cP(\{1, \dots, N\})$. Since $k\cB_N \cong (kA_2)^{\otimes N}$, Corollary~\ref{cor:ascent}(1) transfers failure from $D(kP)$ to $D((kA_2)^{\otimes N})$.
\end{proof}

\section{Wild Kronecker Bricks and Split Homogeneous Toric Fano Varieties}\label{sec:kronecker}

This section proves Theorem~\ref{thm:fano}(2).

\begin{lemma}[$3$-star product embedding of a properly $3$-colored face poset]\label{lem:3-star}
Let $\Sigma$ be the finite properly $3$-colored $2$-dimensional simplicial complex of Theorem~\ref{thm:posets}, with vertex color classes $V(\Sigma) = C_0 \sqcup C_1 \sqcup C_2$. For each $c \in \{0, 1, 2\}$, let $S_c = \{\bot_c\} \sqcup C_c$ be the star poset with unique minimum $\bot_c$ and pairwise incomparable leaves $C_c$. Then the map
\[
  \iota : P = \cF(\Sigma) \longrightarrow S_0 \times S_1 \times S_2, \qquad \iota(\sigma) = (x_0(\sigma), x_1(\sigma), x_2(\sigma)),
\]
where $x_c(\sigma)$ is the unique vertex in $\sigma \cap C_c$ if $\sigma \cap C_c \neq \emptyset$ and $x_c(\sigma) = \bot_c$ otherwise, embeds $P$ as a full subposet of $S_0 \times S_1 \times S_2$. Hence $kP$ is an idempotent corner of $k(S_0 \times S_1 \times S_2) \cong kS_0 \otimes_k kS_1 \otimes_k kS_2$.
\end{lemma}

\begin{proof}
Every nonempty simplex $\sigma \in P$ is fixed by its three intersections $\sigma \cap C_c$, each containing at most one vertex; injectivity of $\iota$ follows at once. Given $\sigma, \tau \in P$, the inclusion $\sigma \subseteq \tau$ holds exactly when, for every color $c \in \{0, 1, 2\}$, either $\sigma \cap C_c = \emptyset$ (meaning $x_c(\sigma) = \bot_c \le x_c(\tau)$) or $\sigma \cap C_c = \tau \cap C_c$ (meaning $x_c(\sigma) = x_c(\tau) \in C_c$). That condition says precisely $x_c(\sigma) \le x_c(\tau)$ in $S_c$ for all three colors. Therefore $\iota$ embeds $P$ as a full subposet, and $kP \cong e(kS_0 \otimes_k kS_1 \otimes_k kS_2)e$ for the idempotent $e = \sum_{\sigma \in P} e_{\iota(\sigma)}$.
\end{proof}

\begin{proposition}[Wild Kronecker brick realization of any finite star over every field]\label{prop:kronecker}
Let $k$ be any field, let $r \ge 3$, and let $K_r$ be the $r$-arrow Kronecker quiver with vertices $0, 1$ and arrows $\alpha_1, \dots, \alpha_r : 0 \to 1$. For any $n \ge 1$, let $S_n = \{\bot\} \sqcup \{1, \dots, n\}$ be the star poset with $n$ leaves. Then there exists a finite direct sum $Q = Q_\bullet(\bot)[1] \oplus \bigoplus_{j=1}^n Q_\bullet(j)$ of compact objects in $D(kK_r)$, where each $Q_\bullet(x)$ is a two-term complex of finitely generated projective right $kK_r$-modules, such that $\cB = \End^\bullet_{kK_r}(Q)$ contains a strict dg subalgebra $\cH^{\mathrm{sh}} \hookrightarrow \cB$ with zero differential that is a quasi-isomorphism and admits unital dg $k$-algebra maps
\[
  kS_n \xrightarrow{\ f\ } \cH^{\mathrm{sh}} \xrightarrow{\ g\ } kS_n \qquad \text{with } g \circ f = \id_{kS_n}.
\]
\end{proposition}

\begin{proof}
Pick $d \ge 1$ satisfying $2^d \ge n + 1$, index the standard bases of $k^d$ and $k^{d+1}$ starting at $1$, and define linear maps $A, B : k^d \to k^{d+1}$ by $A e_i = e_i$ and $B e_i = e_{i+1}$ ($1 \le i \le d$). For each tuple $u = (u_1, \dots, u_d) \in \{0, 1\}^d \subseteq k^d$, set $C_u e_i = u_i e_1$. Let $M_u \in \modcat(kK_r)$ be the $(d, d+1)$-dimensional representation where $\alpha_1, \dots, \alpha_r$ act by $(A, B, C_u, 0, \dots, 0)$.

Any morphism $(D, E) : M_u \to M_v$ obeys the three intertwiner equations
\[
  EA = AD, \qquad EB = BD, \qquad EC_u = C_v D.
\]
The first equation puts $\binom{D}{0}$ in the first $d$ columns of $E$; the second puts $\binom{0}{D}$ in columns $2, \dots, d+1$. Equating columns $2, \dots, d$ forces $D_{1, j+1} = 0$, $D_{i, j+1} = D_{i-1, j}$ ($2 \le i \le d$), and $D_{d, j} = 0$ ($1 \le j \le d - 1$). Walking along diagonals yields $D = c I_d$ for some scalar $c \in k$, and then $E = c I_{d+1}$. From $c C_u = c C_v$, one gets $c = 0$ whenever $u \neq v$, so $\Hom_{kK_r}(M_u, M_v) = k \cdot \delta_{u, v}$. Since $kK_r$ is hereditary,
\[
  \dim_k \Hom_{kK_r}(M_u, M_v) - \dim_k \Ext^1_{kK_r}(M_u, M_v)
  = d^2 + (d+1)^2 - r d(d+1)
  = 1 - (r - 2)d(d+1) < 0.
\]
Hence $\Ext^1_{kK_r}(M_u, M_v) \neq 0$ for every pair $(u, v)$.

Index $n + 1$ distinct tuples in $\{0, 1\}^d$ by the elements $x \in S_n$. Take a two-term finitely generated projective resolution $Q_\bullet(x) = (0 \to Q_1(x) \to Q_0(x) \to 0)$ of $M_x$ in degrees $-1$ and $0$, and form $\cB_0 = \End^\bullet_{kK_r}(\bigoplus_{x \in S_n} Q_\bullet(x))$ with vertex idempotents $e_x \in Z^0(\cB_0)$. Any morphism $\varphi : Q_\bullet(x) \to Q_\bullet(y)$ satisfies $e_y \varphi = \varphi = \varphi e_x$. For every pair $(x, y) \in S_n \times S_n$, pick a $k$-linear complement $V_{x,y}$ to $e_y B^1(\cB_0) e_x$ inside $e_y \cB_0^1 e_x = \Hom_{kK_r}(Q_1(x), Q_0(y))$. Because degree-$1$ maps run from degree $-1$ to degree $0$, all products inside $\cB_0^1$ vanish and $d(\cB_0^1) = 0$. The inclusion
\[
  \cH = \Bigl(\bigoplus_{x \in S_n} k \cdot e_x\Bigr) \oplus \Bigl(\bigoplus_{x,y \in S_n} V_{x,y}\Bigr) \hookrightarrow \cB_0
\]
is a strict quasi-isomorphism of unital dg $k$-algebras with zero differential.

Next set
\[
  Q = Q_\bullet(\bot)[1] \oplus \bigoplus_{j=1}^n Q_\bullet(j), \qquad \cB = \End^\bullet_{kK_r}(Q).
\]
Applying $[1]$ to $Q_\bullet(\bot)$ changes differentials on Hom complexes involving $Q_\bullet(\bot)[1]$ only by a sign and leaves composition untouched, so the subspaces $e_y B^1(\cB_0) e_x$ and $V_{x,y}$ stay unchanged. Re-indexing degrees converts $\cH \hookrightarrow \cB_0$ into a strict quasi-isomorphism $\cH^{\mathrm{sh}} \hookrightarrow \cB$ carrying the same multiplication and zero differential, now placing $V_{j,\bot} \subseteq \Hom_{kK_r}(Q_1(j), Q_0(\bot))$ in degree $0$.

For each leaf $j \in \{1, \dots, n\}$, pick a nonzero element $\alpha_j \in V_{j,\bot}$ and a $k$-linear complement $W_{j,\bot}$ to $k \cdot \alpha_j$ inside $V_{j,\bot}$. Inside $\cH^{\mathrm{sh}}$, $\alpha_j$ sits in degree $0$ and satisfies $e_\bot \alpha_j = \alpha_j = \alpha_j e_j$, just like $e_{\bot,j} \in kS_n$. Because all products in $\bigoplus_{x,y} V_{x,y}$ vanish,
\[
  I = \left(\bigoplus_{j=1}^n W_{j,\bot}\right) \oplus \left(\bigoplus_{(x,y) \notin \{(j,\bot) : 1 \le j \le n\}} V_{x,y}\right)
\]
forms a homogeneous two-sided dg ideal of $\cH^{\mathrm{sh}}$ complementary to $\spanop_k\{e_x, \alpha_j\} \cong kS_n$ in degree $0$. Passing to $\cH^{\mathrm{sh}} \to \cH^{\mathrm{sh}}/I \cong kS_n$ gives the required split dg retraction $kS_n \to \cH^{\mathrm{sh}} \to kS_n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fano}(2)]
For the first two claims, take smooth projective $k$-varieties $Y_0, Y_1, Y_2$ carrying strong exceptional pairs $(E_c, F_c)$ of endomorphism field $k$ and $r_c := \dim_k \Hom_{Y_c}(E_c, F_c) \ge 3$. On $\bP^d_k$ ($d \ge 2$), $(\cO, \cO(1))$ gives $r_c = d + 1 \ge 3$. On a product $\bP^{d_1}_k \times_k \cdots \times_k \bP^{d_m}_k$ ($m \ge 2$, $d_j \ge 1$), the pair $(\cO, \cO(1, \dots, 1))$ gives $r_c = \prod_{j=1}^m (d_j + 1) \ge 4 \ge 3$.

Put $Y = Y_0 \times_k Y_1 \times_k Y_2$ and $G_{\mathrm{tot}} = (E_0 \oplus F_0) \boxtimes (E_1 \oplus F_1) \boxtimes (E_2 \oplus F_2) \in \Perf(Y)$. K\"unneth kills $\Ext^m_Y(G_{\mathrm{tot}}, G_{\mathrm{tot}})$ for all $m \neq 0$ and identifies
\[
  \Lambda := \End_Y(G_{\mathrm{tot}}) \cong kK_{r_0} \otimes_k kK_{r_1} \otimes_k kK_{r_2},
\]
with $E_c, F_c$ ordered for right modules. Inside an h-injective enhancement of $\Dqc(Y)$, good truncation $\tau_{\le 0}$ connects $\RHom_Y(G_{\mathrm{tot}}, G_{\mathrm{tot}})$ to $\Lambda$ by a zig-zag of quasi-isomorphisms. Corollary~\ref{cor:ascent}(2) then provides a fully faithful compact-preserving embedding $D(\Lambda) \hookrightarrow \Dqc(Y)$.

Form $Q = Q_0 \otimes_k Q_1 \otimes_k Q_2$ in $D(\Lambda)$, where $Q_c$ is the compact complex of Proposition~\ref{prop:kronecker} for $n = |C_c|$. Being a bounded complex of finitely generated projective right $\Lambda$-modules, $Q$ is compact in $D(\Lambda)$ with
\[
  \End^\bullet_\Lambda(Q) \cong \End^\bullet_{kK_{r_0}}(Q_0) \otimes_k \End^\bullet_{kK_{r_1}}(Q_1) \otimes_k \End^\bullet_{kK_{r_2}}(Q_2).
\]
Tensoring the maps of Proposition~\ref{prop:kronecker} produces a strict quasi-isomorphism $\cH^{\mathrm{sh}}_0 \otimes_k \cH^{\mathrm{sh}}_1 \otimes_k \cH^{\mathrm{sh}}_2 \hookrightarrow \End^\bullet_\Lambda(Q)$ together with a split dg retraction onto $kS_0 \otimes_k kS_1 \otimes_k kS_2$. Failure for $\Dqc(Y_0 \times_k Y_1 \times_k Y_2 \times_k Z)$ now follows by chaining Theorem~\ref{thm:posets}(2), Lemma~\ref{lem:3-star}, Corollary~\ref{cor:ascent}(1), Proposition~\ref{prop:split-dg}(3), Proposition~\ref{prop:full-embed} for $D(\End^\bullet_\Lambda(Q)) \hookrightarrow D(\Lambda) \hookrightarrow \Dqc(Y)$, and Corollary~\ref{cor:ascent}(3). Grouping any remaining projective factors into $Z$ covers every product of projective spaces whose positive-dimensional factors partition into three blocks, each being either one factor of dimension $\ge 2$ or at least two positive-dimensional factors.

For the third claim, set $Y = Y_1 \times_k \cdots \times_k Y_N$ with $N \ge |V(\Sigma)|$, where each $Y_i$ carries a strong exceptional pair $(E_i, F_i)$ of endomorphism field $k$ and $r_i = \dim_k \Hom_{Y_i}(E_i, F_i) \ge 1$. The same K\"unneth and good-truncation argument embeds $D(\bigotimes_{i=1}^N kK_{r_i}) \hookrightarrow \Dqc(Y)$. Keeping one nonzero arrow of $K_{r_i}$ and sending the other $r_i - 1$ arrows to zero yields a split $k$-algebra retraction $kA_2 \to kK_{r_i} \to kA_2$, and its $N$-fold tensor product retracts $\bigotimes_{i=1}^N kK_{r_i}$ onto $(kA_2)^{\otimes N}$. Failure for $\Dqc(Y_1 \times_k \cdots \times_k Y_N)$ then follows from Theorem~\ref{thm:posets}(3), Proposition~\ref{prop:split-dg}(3), and Corollary~\ref{cor:ascent}(2).

On the Hirzebruch surface $F_1 = \Bl_{\mathrm{pt}}(\bP^2_k)$ with exceptional curve $E \cong \bP^1_k$, take the exact sequences
\[
  0 \longrightarrow \cO \longrightarrow \cO(E) \longrightarrow \cO_E(-1) \longrightarrow 0,
  \qquad
  0 \longrightarrow \cO(-E) \longrightarrow \cO \longrightarrow \cO_E \longrightarrow 0.
\]
Vanishing of $\bR\Gamma(E, \cO_E(-1))$ implies $\RHom(\cO, \cO(E)) \simeq k$ from the first sequence. In the second sequence, restriction $\bR\Gamma(\cO) \to \bR\Gamma(\cO_E) \simeq k$ is bijective, so $\RHom(\cO(E), \cO) \simeq \bR\Gamma(F_1, \cO(-E)) = 0$. Hence $(\cO, \cO(E))$ is a strong exceptional pair with $\dim_k \Hom(\cO, \cO(E)) = 1$.
\end{proof}

\section{Rank-Two Steiner Bundles, Surfaces, Strict DG Two-Degree Truncation, and Maximal Fibers}\label{sec:steiner-main}

This section proves Theorem~\ref{thm:varieties} and the maximal-cardinality strengthening in Theorem~\ref{thm:fano}(1) simultaneously, at the universal twist $2$ over every field $k$.

\subsection{Rank-Two Steiner Bundles of Fixed Determinant \texorpdfstring{$\cO(2)$}{O(2)} on \texorpdfstring{$\bP^2$}{P2}}\label{sec:steiner}

Let $E$ be a field extension of $k$ and let $x, y, z$ be homogeneous coordinates on $\bP^2_E$. For any scalar $u \in E$, define the $4 \times 2$ matrix of linear forms
\[
  M_u(x, y, z) = x A + y B + z C_u =
  \begin{pmatrix}
    x + u z & 0 \\
    y & x \\
    z & y \\
    0 & z
  \end{pmatrix},
\]
defining a morphism of vector bundles $\phi_u : \cO_{\bP^2_E}(-1)^2 \to \cO_{\bP^2_E}^4$.

\begin{lemma}[Steiner bundles $V_u$ of rank $2$ and sharp twist vanishing]\label{lem:steiner}
\mbox{}
\begin{enumerate}
  \item For every $u \in E$, the morphism $\phi_u$ is fiberwise injective at every geometric point $[x:y:z] \in \bP^2(\overline{E})$. Hence its cokernel $V_u = \coker(\phi_u)$ is a locally free sheaf (vector bundle) of rank $2$ on $\bP^2_E$ with $\det(V_u) \cong \cO_{\bP^2_E}(2)$, admitting the two-term locally free resolution
  \[
    Q_u := \bigl( 0 \longrightarrow \cO_{\bP^2_E}(-1)^2 \xrightarrow{\ \phi_u\ } \cO_{\bP^2_E}^4 \longrightarrow 0 \bigr)
  \]
  in cohomological degrees $-1$ and $0$.
  \item For all $u, v \in E$, the global chain Hom complex $\Hom_{\bP^2_E}^\bullet(Q_u, Q_v)$ computes $\RHom_{\bP^2_E}(V_u, V_v)$, vanishes outside degrees $\{0, 1\}$, and satisfies
  \[
    \Hom_{\bP^2_E}(V_u, V_v) \cong
    \begin{cases}
      E \cdot \id_{V_u} & \text{if } u = v, \\
      0 & \text{if } u \neq v,
    \end{cases}
    \qquad \dim_E \Ext^1_{\bP^2_E}(V_u, V_v) = 4 + \delta_{u,v},
    \qquad \Ext^{\ge 2}_{\bP^2_E}(V_u, V_v) = 0.
  \]
  \item For all $u, v \in E$:
  \begin{itemize}
    \item $H^0(\bP^2_E, V_u^\vee \otimes V_v(-s)) = 0$ for every integer $s \ge 1$;
    \item $H^q(\bP^2_E, V_u^\vee \otimes V_v(-s)) = 0$ for every integer $s \ge 4$ and every $q \in \{0, 1\}$.
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The three $2 \times 2$ minors of $M_u(x,y,z)$ on rows $(3, 4)$, $(2, 3)$, and $(1, 2)$ are
\[
  z^2, \qquad y^2 - xz, \qquad x(x + uz).
\]
If all three vanish at $[x:y:z] \in \bP^2(\overline{E})$, then $z^2 = 0$ gives $z = 0$; next $y^2 - xz = y^2 = 0$ gives $y = 0$; finally $x(x + uz) = x^2 = 0$ gives $x = 0$, which is impossible in any characteristic (including $2$). Thus $\phi_u$ has column rank $2$ everywhere. Its cokernel $V_u$ is locally free of rank $4 - 2 = 2$, with $\det(V_u) \cong \det(\cO^4) \otimes \det(\cO(-1)^2)^{-1} \cong \cO(2)$.

(2) Between terms of $Q_u$ and $Q_v$, every sheaf $\mathcal{H}\mathit{om}(\cO(-a), \cO(-b))$ is a direct sum of $\cO(-1)$, $\cO$, and $\cO(1)$. All three have vanishing higher cohomology on $\bP^2_E$, so $\Hom^\bullet_{\bP^2_E}(Q_u, Q_v)$ computes $\RHom_{\bP^2_E}(V_u, V_v)$. Since $\Hom(\cO, \cO(-1)) = 0$, this complex vanishes outside degrees $\{0, 1\}$. Therefore $\Ext^{\ge 2}(V_u, V_v) = 0$ and $\Hom(V_u, V_v) = Z^0\Hom^\bullet(Q_u, Q_v)$.

A degree-$0$ cocycle consists of matrices $(D, F) \in M_2(E) \times M_4(E)$ obeying
\[
  FA = AD, \qquad FB = BD, \qquad FC_u = C_v D.
\]
By $FA = AD$, the first two columns of $F$ match $\binom{D}{0}$; by $FB = BD$, columns $2$ and $3$ match $\left(\begin{smallmatrix} 0 \\ D \\ 0 \end{smallmatrix}\right)$. Matching column $2$ forces $D_{12} = 0$, $D_{22} = D_{11}$, and $D_{21} = 0$, so $D = c I_2$ for some $c \in E$, and the first three columns of $F$ become $c e_1, c e_2, c e_3$. Evaluating $F C_u = c C_v$ on $e_1$ produces $c e_3 + c u e_1 = F(e_3 + u e_1) = c(e_3 + v e_1)$, so $c(u - v) = 0$; evaluating on $e_2$ forces $F e_4 = c e_4$. Thus $(D, F)$ vanishes for $u \neq v$ and equals $(c I_2, c I_4)$ when $u = v$. Computing the Euler characteristic directly gives
\begin{align*}
  \chi(V_u, V_v)
  &= \dim \Hom(\cO(-1)^2, \cO(-1)^2) + \dim \Hom(\cO^4, \cO^4) - \dim \Hom(\cO(-1)^2, \cO^4) \\
  &= 4 + 16 - 2 \cdot 4 \cdot 3 = -4,
\end{align*}
so $\dim_E \Ext^1(V_u, V_v) = \dim_E \Hom(V_u, V_v) - \chi(V_u, V_v) = 4 + \delta_{u,v}$.

(3) Fix $s \ge 1$ and pick a nonzero section $h \in H^0(\bP^2_E, \cO(s))$. Multiplication by $h$ embeds $H^0(\bP^2_E, V_u^\vee \otimes V_v(-s)) = \Hom(V_u, V_v(-s))$ into $\Hom(V_u, V_v) = E \cdot \delta_{u,v} \cdot \id$. Because no nonzero scalar multiple of $\id_{V_u}$ vanishes along $\{h = 0\}$, the space $H^0(\bP^2_E, V_u^\vee \otimes V_v(-s))$ must be zero.

Suppose now $s \ge 4$. Serre duality on $\bP^2_E$ reads
\[
  H^1(\bP^2_E, V_u^\vee \otimes V_v(-s))^* \cong H^1(\bP^2_E, V_v^\vee \otimes V_u(s - 3)).
\]
Because $V_v$ has rank $2$ and determinant $\cO(2)$, its dual satisfies $V_v^\vee \cong V_v(-2)$. Hence $V_v^\vee \otimes V_u(s - 3) \cong V_v \otimes V_u(s - 5)$. The tensor product $Q_v \otimes Q_u(s - 5)$ resolves this bundle by locally free sheaves in degrees $-2, -1, 0$:
\[
  0 \longrightarrow \cO(s - 7)^4 \longrightarrow \cO(s - 6)^{16} \longrightarrow \cO(s - 5)^{16} \longrightarrow V_v \otimes V_u(s - 5) \longrightarrow 0.
\]
Since $s - 6 \ge -2$ and $s - 5 \ge -1$, higher cohomology vanishes for $\cO(s - 6)$ and $\cO(s - 5)$ on $\bP^2_E$. In degree $-2$, $\cO(s - 7)$ can contribute cohomology only at $q = 0$ (total degree $-2$) or $q = 2$ (total degree $0$), never in total degree $1$. That kills $H^1(\bP^2_E, V_v \otimes V_u(s - 5))$, and by duality $H^1(\bP^2_E, V_u^\vee \otimes V_v(-s)) = 0$.
\end{proof}

\subsection{Complete Intersection Existence, Topology, and Sharp Low-Degree Koszul Vanishing}

Put $X = (\bP^2_k)^3$, whose canonical bundle is $\omega_X = \cO_X(-3, -3, -3)$.

\begin{lemma}[Existence and topology of smooth complete intersections over every field]\label{lem:ci-exist}
\mbox{}
\begin{enumerate}
  \item Over every field $k$ and for each $d \in \{2, 3, 4, 5\}$, there exist chains of successive smooth hypersurface cuts $X = X_0 \supset X_1 \supset \cdots \supset X_{6-d} = Y$ of multidegrees $\ba_r \ge (2, 2, 2)$ (and when $d = 5$, of any ample multidegree $\ba_1 \ge (1, 1, 1)$ over infinite $k$, or arbitrarily large Segre multidegrees $(m, m, m)$ over finite $k$).
  \item For every such chain down to dimension $d \ge 2$, the resulting smooth complete intersection $Y$ is geometrically connected with trivial geometric \'etale fundamental group $\pi_1^{\et}(Y_{\overline{k}}) = 1$ (and classically simply connected when $k = \bC$).
  \item Every smooth complete intersection $Y = H_1 \cap \cdots \cap H_{6-d} \subset X$ of dimension $d \in \{2, 3, 4\}$ cut by multidegrees $\ba_r \ge (2, 2, 2)$ has ample canonical bundle $\omega_Y$; for $d = 5$, smooth hypersurfaces of tridegrees $(1,1,1)$ and $(2,2,2)$ are smooth Fano fivefolds (with $\omega_Y^{-1}$ ample).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Under the Segre embedding $X = (\bP^2_k)^3 \hookrightarrow \bP^{26}_k$, $\cO_{\bP^{26}_k}(1)|_X \cong \cO_X(1, 1, 1)$. Over an infinite field $k$, $\cO_X(\ba_r)$ is very ample for all $\ba_r \ge (1, 1, 1)$, so Bertini's theorem gives successive smooth hypersurface sections of any chosen ample multidegrees. Over a finite field $k = \bF_q$, apply Poonen's Bertini theorem~\cite[Theorem~1.1]{Poo04} step by step inside $\bP^{26}_k$: at step $r$, $\dim X_{r-1} = 7 - r \ge 3$, and degree-$m$ hypersurfaces cutting out a smooth scheme-theoretic intersection $X_r = H_r \cap X_{r-1}$ of dimension $6 - r$ have positive density $\zeta_{X_{r-1}}(8 - r)^{-1} > 0$ as $m \to \infty$. Every ample hypersurface meets $X_{r-1}$ nontrivially; this gives smooth cuts of arbitrarily large Segre multidegrees $(m_r, m_r, m_r) \ge (2, 2, 2)$.

(2) At step $r$, $X_{r-1}$ is smooth, geometrically connected, and projective of dimension $7 - r \ge 3$. Every closed point of $(X_{r-1})_{\overline{k}}$ has a regular local ring of depth at least $3$, and $X_r$ is an ample effective Cartier divisor on $X_{r-1}$. Applying Grothendieck--Lefschetz~\cite[Expos\'e~XII, Corollaire~3.5, pp.~152--153]{SGA2} down to dimension $d \ge 2$ shows that $Y_{\overline{k}}$ is connected and
\[
  \pi_1^{\et}(Y_{\overline{k}}) \xrightarrow{\ \sim\ } \pi_1^{\et}(X_{\overline{k}}) = 1.
\]
For $k = \bC$, the classical Lefschetz hyperplane theorem gives $\pi_1^{\mathrm{top}}(Y(\bC)) \xrightarrow{\sim} \pi_1^{\mathrm{top}}((\bP^2(\bC))^3) = 1$.

(3) Label the three $\bP^2$ factors by $l \in \{0, 1, 2\}$. Adjunction gives
\[
  \omega_Y \cong \cO_Y\!\left(-3 + \sum_{r=1}^{6-d} a_{r,0},\; -3 + \sum_{r=1}^{6-d} a_{r,1},\; -3 + \sum_{r=1}^{6-d} a_{r,2}\right).
\]
For $d \in \{2, 3, 4\}$, $6 - d \ge 2$ and $a_{r,l} \ge 2$ force $-3 + \sum_r a_{r,l} \ge 1 > 0$ in all three coordinates; hence $\omega_Y$ is ample. For $d = 5$ with tridegree $(1,1,1)$ or $(2,2,2)$, $\omega_Y^{-1}$ is $\cO_Y(2,2,2)$ or $\cO_Y(1,1,1)$, which is ample.
\end{proof}

\begin{lemma}[Sharp low-degree Koszul cohomology comparison on $Y \subset X$]\label{lem:koszul}
Let $Y \subset X = (\bP^2_k)^3$ be either a smooth ample hypersurface ($d = 5$, $c = 1$, multidegree $\ba_1 \ge (1,1,1)$) or a smooth complete intersection of dimension $d \in \{2, 3, 4\}$ ($c = 6 - d \in \{2, 3, 4\}$) cut out by hypersurfaces of multidegrees $\ba_1, \dots, \ba_c \in \bZ_{\ge 2}^3$. Let $E/k$ be any field extension, and let $T_1 = V_{u_0} \boxtimes V_{u_1} \boxtimes V_{u_2}$ and $T_2 = V_{v_0} \boxtimes V_{v_1} \boxtimes V_{v_2}$ be external products of rank-$2$ Steiner bundles of Lemma~\ref{lem:steiner} on $X_E$. Then restriction to $Y_E$ induces
\[
  \Ext^0_{X_E}(T_1, T_2) \xrightarrow{\ \sim\ } \Ext^0_{Y_E}(T_1|_{Y_E}, T_2|_{Y_E}),
  \qquad
  \Ext^1_{X_E}(T_1, T_2) \xrightarrow{\ \sim\ } \Ext^1_{Y_E}(T_1|_{Y_E}, T_2|_{Y_E}),
\]
and an injection $\Ext^2_{X_E}(T_1, T_2) \hookrightarrow \Ext^2_{Y_E}(T_1|_{Y_E}, T_2|_{Y_E})$.
\end{lemma}

\begin{proof}
Set $\cF = T_1^\vee \otimes T_2 = (V_{u_0}^\vee \otimes V_{v_0}) \boxtimes (V_{u_1}^\vee \otimes V_{v_1}) \boxtimes (V_{u_2}^\vee \otimes V_{v_2})$ on $X_E$. Then $\Ext^q_{X_E}(T_1, T_2) = H^q(X_E, \cF)$ and $\Ext^q_{Y_E}(T_1|_{Y_E}, T_2|_{Y_E}) = H^q(Y_E, \cF|_{Y_E})$. Let $\cI_Y \subset \cO_{X_E}$ be the ideal sheaf of $Y_E \subset X_E$. The truncated Koszul complex $M^\bullet$, placed in degrees $\{-(c-1), \dots, -1, 0\}$ with $M^{-(j-1)} = \bigoplus_{|J| = j} \cF(-\ba_J)$ ($1 \le j \le c$, $\ba_J = \sum_{r \in J} \ba_r$), is a locally free resolution of $\cI_Y \otimes \cF$.

Inspect the hypercohomology spectral sequence $E_1^{p, q} = H^q(X_E, M^p) \implies H^{p+q}(X_E, \cI_Y \otimes \cF)$. At $p = 0$ ($j = 1$), every coordinate of $\ba_r$ is at least $1$. Lemma~\ref{lem:steiner}(3) gives $H^0(\bP^2_E, V_{u_l}^\vee \otimes V_{v_l}(-a_{r,l})) = 0$ on all three factors $l = 0, 1, 2$. By K\"unneth, $H^q(X_E, \cF(-\ba_r)) = 0$ for $q < 3$, so every nonzero $E_1^{0, q}$ sits in total degree $q \ge 3$.

Now check $p = -(j - 1)$ for $2 \le j \le c$. That range arises only when $c \in \{2, 3, 4\}$, in which case every $\ba_r \ge (2, 2, 2)$ and every entry of $\ba_J = \sum_{r \in J} \ba_r$ is at least $2j \ge 4$. By Lemma~\ref{lem:steiner}(3), both $H^0$ and $H^1$ vanish on each of the three $\bP^2_E$ factors, so K\"unneth forces $H^q(X_E, \cF(-\ba_J)) = 0$ whenever $q < 6$. Only $q = 6$ can survive, and its total degree satisfies
\[
  p + q = 6 - (j - 1) = 7 - j \ge 7 - c \ge 7 - 4 = 3.
\]
It follows that $H^n(X_E, \cI_Y \otimes \cF) = 0$ for $n \le 2$. Feeding this vanishing into the cohomology sequence of $0 \to \cI_Y \otimes \cF \to \cF \to \cF|_{Y_E} \to 0$ gives isomorphisms on $H^0$ and $H^1$ together with an injection on $H^2$.
\end{proof}

\subsection{A Family of \texorpdfstring{$\kappa$}{kappa} Disjoint Copies via Semilinear Galois Descent}

Fix the finite properly $3$-colored simplicial $2$-complex $\Sigma$ of Theorem~\ref{thm:posets}, with face poset $P = \cF(\Sigma)$ and vertex color classes $C_0 \sqcup C_1 \sqcup C_2$. For each face $q \in P$, define its set of present colors
\[
  \col(q) := \{ c \in \{0, 1, 2\} : q \cap C_c \neq \emptyset \} \subseteq \{0, 1, 2\},
\]
so $|\col(q)| = |q| \in \{1, 2, 3\}$. Put $M = |V(\Sigma)| + 3$, let $\kappa = \max(\aleph_0, |k|)$, and fix an index set $I$ of cardinality $\kappa$.

For each $i \in I$, pick a finite separable extension $k_i / k$ together with $M$ parameters $\{ u_{i, c, x} : c \in \{0, 1, 2\},\ x \in S_c = \{\bot_c\} \sqcup C_c \} \subseteq k_i$ such that $k(u_{i, c, x}) = k_i$ for every parameter and the $\Gal(\overline{k}/k)$-orbits of all parameters $u_{i, c, x}$ (across all $i \in I$, $c \in \{0, 1, 2\}$, and $x \in S_c$) are pairwise disjoint in $\overline{k}$:
\begin{itemize}
  \item When $k$ is infinite, set $k_i = k$ for every $i \in I$ (making $k(u_{i,c,x}) = k = k_i$ automatic) and split $k$ into $\kappa$ pairwise disjoint subsets of cardinality $M$.
  \item When $k = \bF_q$ is finite ($\kappa = \aleph_0$), pick strictly increasing primes $h_1 < h_2 < \dots$ satisfying $(q^{h_i} - q) / h_i \ge M$, set $k_i = \bF_{q^{h_i}}$, and draw $M$ elements from $k_i \setminus \bF_q$ lying in pairwise distinct Frobenius orbits of size $h_i$. Prime degree $[k_i : \bF_q] = h_i$ forces every $u \in k_i \setminus \bF_q$ to be primitive ($\bF_q(u) = k_i$), and distinct primes keep all Frobenius orbits disjoint across all $i, c, x$.
\end{itemize}

For each $i \in I$ and each nonempty face $p \in P$, form the external tensor product of the two-term locally free resolutions of Lemma~\ref{lem:steiner}(1) over $X_{k_i}$:
\[
  Q_{i, p} := Q_{u_{i, 0, x_0(p)}} \boxtimes_{k_i} Q_{u_{i, 1, x_1(p)}} \boxtimes_{k_i} Q_{u_{i, 2, x_2(p)}} \in \Perf(X_{k_i}),
\]
resolving $T_{i, p} = V_{u_{i,0,x_0(p)}} \boxtimes V_{u_{i,1,x_1(p)}} \boxtimes V_{u_{i,2,x_2(p)}}$ on $X_{k_i}$. Let $\pi_i : X_{k_i} \to X$ be the finite \'etale projection, and define the pushdown bounded locally free complex on $X$ over $k$:
\[
  E_{i, p} := (\pi_i)_* Q_{i, p} \in \Perf(X).
\]
Under flat base change to any finite Galois extension $L/k$ containing $k_i$, one has $X_{k_i} \times_k L \cong \bigsqcup_{\sigma : k_i \hookrightarrow L} X_L$ and
\[
  (E_{i, p})_L \cong \bigoplus_{\sigma : k_i \hookrightarrow L} \sigma^* Q_{i, p},
\]
where the same field embedding $\sigma$ acts on all three coordinates of $Q_{i, p}$.

\begin{proposition}[Galois-equivariant strict graded model $\cH$ on $X$]\label{prop:galois-model}
Let $\cG_X$ be the small dg $k$-category with object set $I \times P$ and morphism complexes $\cG_X((i, p), (j, q)) = \Hom^\bullet_X(E_{i, p}, E_{j, q})$ (ordinary global chain maps of locally free complexes on $X$). Then $\cG_X$ computes the full derived morphisms $\RHom_X(E_{i, p}, E_{j, q})$ and contains a strict dg $k$-subcategory $\cH \hookrightarrow \cG_X$ with zero differential ($d|_{\cH} = 0$) such that:
\begin{enumerate}
  \item The inclusion $\cH \hookrightarrow \cG_X$ is a quasi-equivalence of small dg $k$-categories, with $\cH$ concentrated in degrees $0, 1, 2, 3$.
  \item In degree $0$, $\cH^0((i, p), (j, q)) = k_i \cdot \id_{E_{i,p}}$ if $(i, p) = (j, q)$ and $0$ otherwise (where $k_i$ acts on $E_{i,p} = (\pi_i)_* Q_{i,p}$ by its $k_i$-bundle scalar action).
  \item For every $i \neq j$ and all $p, q \in P$, $\cH^m((i, p), (j, q)) = 0$ for all $m \in \{0, 1, 2\}$.
  \item There is a strict dg $k$-subcategory $\cA = \bigsqcup_{i \in I} \cA_i \subseteq \cH$ (concentrated in degrees $\{0, 1, 2\}$) and a complementary two-sided graded ideal $\cJ_{\mathrm{ret}} \subset \cH$ (so $\cH = \cA \oplus \cJ_{\mathrm{ret}}$ on graded Hom spaces), yielding strict split dg $k$-functors $\cA \to \cH \to \cA$ (and $\cA \to \cH/\cH^{\ge 3} \to \cA$) composing to $\id_{\cA}$, such that $D(\cA_i) \simeq D(k_i P)$ for every $i \in I$ and $D(\cA) \simeq \prod_{i \in I} D(k_i P)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Pick a finite Galois extension $L/k$ containing both $k_i$ and $k_j$. By Lemma~\ref{lem:steiner}(2) and K\"unneth, $\Hom^\bullet_{X_L}((E_{i,p})_L, (E_{j,q})_L)$ computes $\RHom_{X_L}((E_{i,p})_L, (E_{j,q})_L)$; flat base change then implies that $\cG_X$ computes $\RHom_X(E_{i,p}, E_{j,q})$.

Let $\Gamma = \Gal(\overline{k}/k)$ act on the set $\Omega \subset \overline{k}$ of Galois conjugates of the parameters $u_{i,c,x}$, and diagonally on $\Omega \times \Omega$, where the stabilizer of $(u, v)$ is $\Gal(\overline{k} / k(u, v))$. Pick one representative $(u, v)$ in every $\Gamma$-orbit. Whenever an orbit contains a star pair $(u_{i, c, v_0}, u_{i, c, \bot_c})$ ($i \in I$, $c \in \{0, 1, 2\}$, $v_0 \in C_c$), choose that pair as the representative; because all parameter orbits are disjoint, these star pairs sit in pairwise distinct $\Gamma$-orbits.

Over $k(u, v)$, select a $k(u, v)$-linear complement $W^1_{u, v}$ to $B^1_{u, v}$ in $\Hom^1_{\bP^2_{k(u,v)}}(Q_u, Q_v)$. For a star pair $(u, v) = (u_{i, c, v_0}, u_{i, c, \bot_c})$, $k(u) = k(v) = k_i$ gives $k(u, v) = k_i$; pick a nonzero element $\alpha_{i, c, v_0} \in W^1_{u, v}$ and a $k_i$-linear complement $W'_{u, v}$ to $k_i \cdot \alpha_{i, c, v_0}$ inside $W^1_{u, v}$. Transport these choices along $\Gamma$ by putting $W^1_{\sigma(u), \sigma(v)} := \sigma(W^1_{u, v})$, $\alpha_{\sigma} := \sigma(\alpha)$, and $W'_{\sigma(u),\sigma(v)} := \sigma(W'_{u,v})$ for $\sigma \in \Gamma$. Stabilizers fix $k(u, v)$-subspaces, so the transport is well defined. Since $Q_u$ lives in degrees $-1$ and $0$, degree-$1$ compositions vanish on $\bP^2_{\overline{k}}$ and $d$ vanishes on $W^1_{u, v}$.

For any finite collection $(i_1, p_1), \dots, (i_m, p_m)$, choose a finite Galois extension $L/k$ containing $k_{i_1}, \dots, k_{i_m}$ and extend scalars on each $W^1_{u_c, v_c}$ to $L$. Given $\tau_1 = (u_0, u_1, u_2)$ and $\tau_2 = (v_0, v_1, v_2)$ in $L^3 \cap \Omega^3$, put
\[
  H_c(u_c, v_c) =
  \begin{cases}
    L \cdot \id_{Q_{u_c}} \oplus W^1_{u_c, v_c} & \text{if } u_c = v_c, \\
    W^1_{u_c, v_c} & \text{if } u_c \neq v_c.
  \end{cases}
\]
Inside $\Hom^\bullet_{X_L}(Q_{\tau_1}, Q_{\tau_2})$ under Koszul signs, the triple tensor product $H_0(u_0, v_0) \otimes_L H_1(u_1, v_1) \otimes_L H_2(u_2, v_2)$ forms a $\Gal(L/k)$-equivariant subcomplex with zero differential; it is closed under composition and maps isomorphically onto $H^*(\Hom^\bullet_{X_L}(Q_{\tau_1}, Q_{\tau_2}))$. Semilinear Galois descent holds in every characteristic without dividing by $|\Gal(L/k)|$. Define $\cH \subseteq \cG_X$ by taking $\Gal(L/k)$-invariants:
\[
  \cH((i,p), (j,q)) := \Bigl(\bigoplus_{\sigma : k_i \hookrightarrow L} \bigoplus_{\tau : k_j \hookrightarrow L} \Hom^\bullet_{X_L}(\sigma^* Q_{i,p}, \tau^* Q_{j,q}) \cap H_{\mathrm{eq}}\Bigr)^{\Gal(L/k)},
\]
where $H_{\mathrm{eq}}$ denotes the equivariant model above. Then $\cH$ is a strict $k$-linear dg subcategory with $d|_{\cH} = 0$ whose base change to $L$ recovers $H_{\mathrm{eq}}$, so $\cH \hookrightarrow \cG_X$ is a quasi-equivalence.

Claims~(1)--(3) drop directly out of Lemma~\ref{lem:steiner}(2) and K\"unneth over $L$. If $(i, p) \neq (j, q)$ and either $i \neq j$ or $\sigma \neq \tau$, all three factors carry distinct parameters; then $\Hom = 0$ in every coordinate, and the $(\sigma, \tau)$-block sits purely in degree $3$. If $i = j$ and $\sigma = \tau$ with $p \neq q$, at least one coordinate differs, so degree $0$ vanishes. At $(i, p) = (j, q)$, diagonal blocks $\sigma = \tau$ give $\bigoplus_{\sigma : k_i \hookrightarrow L} L \cdot \id_{\sigma^* Q_{i,p}}$ in degree $0$, whose $\Gal(L/k)$-invariants equal $k_i \cdot \id_{E_{i,p}}$, while off-diagonal blocks $\sigma \neq \tau$ sit entirely in degree $3$.

For~(4), take $i \in I$ and $p \subseteq q$ in $P$, and define
\[
  b^{(i)}_{p, q} := \bigotimes_{c=0}^2 \gamma_c \in \Hom^{|q|-|p|}_{X_{k_i}}(Q_{i, q}, Q_{i, p}),
\]
with $\gamma_c = \alpha_{i, c, x_c(q)}$ when $c \in \col(q) \setminus \col(p)$ and $\gamma_c = \id$ otherwise. Let $\cA_i((i, q), (i, p))$ be the $k$-subspace of $\cH^{|q|-|p|}((i, q), (i, p))$ consisting of descended maps whose split matrix over $L$ has diagonal blocks $\sigma(\lambda b^{(i)}_{p, q})$ ($\sigma : k_i \hookrightarrow L$, $\lambda \in k_i$) and zero off-diagonal blocks. Write $\beta^{(i)}_{p, q}$ for the map at $\lambda = 1$, i.e., the pushdown of $b^{(i)}_{p, q}$. Each space $\cA_i((i, q), (i, p))$ is one-dimensional over the diagonal field $k_i$, and composition on $\cA = \bigsqcup_{i \in I} \cA_i$ acts block by block.

Build $\cJ_{\mathrm{ret}} \subset \cH$ by Galois descent from the $\Gal(L/k)$-invariant $L$-span of three pieces: cross-copy blocks ($i \neq j$, degree $3$), cross-embedding blocks ($\sigma \neq \tau$, degree $3$), and diagonal-block elementary tensors $\gamma_0 \otimes \gamma_1 \otimes \gamma_2$ ($i = j$, $\sigma = \tau$) where at least one factor $\gamma_c$ lies in a discarded degree-$1$ subspace ($W'_{\sigma(u), \sigma(v)}$ for a star pair, or $W^1_{\sigma(u), \sigma(v)}$ for any non-star pair, equal labels included). In bases adapted to these splittings, a diagonal-block basis tensor escapes $\cJ_{\mathrm{ret}}$ precisely when every $\gamma_c$ is a scalar identity or a multiple of $\sigma(\alpha_{i, c, x_c(q)})$, which occurs exactly for $p \subseteq q$ with the tensor proportional to $\sigma(b^{(i)}_{p, q})$. Thus $\cH = \cA \oplus \cJ_{\mathrm{ret}}$ in every graded Hom space.

Check that $\cJ_{\mathrm{ret}}$ is a two-sided graded ideal of $\cH$. Any positive-degree map multiplies a degree-$3$ cross-copy or cross-embedding block into $\cH^{\ge 4} = 0$, and degree-$0$ identities preserve each block. For a nonzero product of two diagonal-block elementary tensors where one carries a discarded degree-$1$ factor $\gamma_c$, the companion factor in coordinate $c$ must be a degree-$0$ scalar identity because degree-$1$ products on $\bP^2$ are zero. The product therefore stays in $\cJ_{\mathrm{ret}}$. Inclusion and quotient modulo $\cJ_{\mathrm{ret}}$ give strict split dg $k$-functors $\cA \to \cH \to \cA$ composing to $\id_{\cA}$. Every face $p \in P$ is nonempty, so $|q| - |p| \le 2$; $\cA$ is supported in degrees $\{0, 1, 2\}$, and both functors factor through $\cH / \cH^{\ge 3}$.

It remains to verify $D(\cA_i) \simeq D(k_i P)$ by fixing Koszul signs explicitly. For $i \in I$ and $p \subseteq q$ in $P$, put
\begin{align*}
  s(p, q) &:= \sum_{c \in \col(q) \setminus \col(p)} \#\{ c' \in \{0, 1, 2\} \setminus \col(q) : c' < c \}, \\
  \tilde{\beta}^{(i)}_{p, q} &:= (-1)^{s(p, q)} \beta^{(i)}_{p, q} \in \cA_i^{|q|-|p|}((i, q), (i, p)).
\end{align*}
For a chain $p \subseteq q \subseteq r$ in $P$, write $U = \col(q) \setminus \col(p)$ and $V = \col(r) \setminus \col(q)$. These disjoint subsets of $\{0, 1, 2\}$ satisfy $U \sqcup V = \col(r) \setminus \col(p)$ and $\{0, 1, 2\} \setminus \col(q) = (\{0, 1, 2\} \setminus \col(r)) \sqcup V$. Subtracting exponents leaves
\[
  s(p, q) + s(q, r) - s(p, r)
  = \sum_{c \in U} \#\{ c' \in V : c' < c \}
  = \#\{ (c, c') \in U \times V : c > c' \}.
\]
In the graded composition $\beta^{(i)}_{p, q} \circ \beta^{(i)}_{q, r}$, every degree-$1$ entry at $c \in U$ (left factor) moves past every degree-$1$ entry at $c' \in V$ (right factor) with $c' < c$, contributing the Koszul sign $(-1)^{\#\{(c, c') \in U \times V : c > c'\}}$. Consequently,
\[
  \tilde{\beta}^{(i)}_{p, q} \circ \tilde{\beta}^{(i)}_{q, r}
  = (-1)^{s(p, q) + s(q, r)} (-1)^{\#\{(c, c') \in U \times V : c > c'\}} \beta^{(i)}_{p, r}
  = (-1)^{s(p, r)} \beta^{(i)}_{p, r}
  = \tilde{\beta}^{(i)}_{p, r}
\]
in arbitrary characteristic, characteristic $2$ included. The shifted representables $\{ \cA_i(-, (i, p))[3 - |p|] : p \in P \}$ in $D(\cA_i)$ therefore have dg endomorphism algebra concentrated in degree $0$ and isomorphic to $k_i P$, under the correspondence $\tilde{\beta}^{(i)}_{p, q} \leftrightarrow e_{p, q} = e_p e_{p,q} e_q$. By Keller's derived Morita theorem~\cite[Lemma~3.10]{Kel06}, $D(\cA_i) \simeq D(k_i P)$ for every $i \in I$, and thus $D(\cA) \simeq \prod_{i \in I} D(k_i P)$.
\end{proof}

\subsection{Small Drinfeld DG Quotient and Strict Two-Degree Truncation on \texorpdfstring{$Y \subset X$}{Y in X}}\label{sec:truncation}

Let $Y \subset X = (\bP^2_k)^3$ be a smooth ample hypersurface ($d = 5$) or a smooth complete intersection of dimension $d \in \{2, 3, 4\}$ cut out by hypersurfaces of multidegrees $\ge (2, 2, 2)$.

To stay within small dg categories rather than quotienting all complexes at once, form a small Drinfeld dg quotient on $Y$. Set $P_{i,p} := E_{i,p}|_Y$ for each $(i, p) \in I \times P$, and fix a quasi-isomorphism $u_{i,p} : P_{i,p} \to J_{i,p}$ into an h-injective complex $J_{i,p}$ of quasi-coherent $\cO_Y$-modules, with acyclic mapping cone $K_{i,p} = \cone(u_{i,p})$. Let $\cM_Y$ be the small full dg $k$-subcategory of quasi-coherent $\cO_Y$-module complexes on $\{ P_{i,p}, J_{i,p}, K_{i,p} : (i, p) \in I \times P \}$, and let $\cN_Y \subset \cM_Y$ be the full dg subcategory on $\{ K_{i,p} \}$. Since every complex over the field $k$ is homotopically flat, Drinfeld's condition~(3.3)--(3.4) holds automatically and defines the small Drinfeld dg quotient $\cM_Y / \cN_Y$~\cite[\S\S3.1--3.4]{Dri04}. Write $\cC_Y \subset \cM_Y / \cN_Y$ for the full dg subcategory on $\{ P_{i,p} \}$, and $\cJ_Y \subset \cM_Y$ for the full dg subcategory on $\{ J_{i,p} \}$ before passing to the quotient.

\begin{proposition}[Small Drinfeld comparison and strict two-degree truncation split on $Y$]\label{prop:truncation}
\mbox{}
\begin{enumerate}
  \item A zig-zag of quasi-equivalences of small dg $k$-categories connects the full dg subcategory $\cC_Y$ to the h-injective full dg subcategory $\cJ_Y$, compatibly with ordinary chain maps on $\{ P_{i,p} \}$ via postcomposition with $u_{i,p}$. Restricting global chain maps from $X$ to $Y$ and composing with $\cM_Y \to \cM_Y / \cN_Y$ therefore gives a strict dg $k$-functor $\rho : \cH \to \cC_Y$ inducing the derived restriction maps on cohomology.
  \item There are a small dg $k$-subcategory $\cB_Y \hookrightarrow \cC_Y$ (a quasi-equivalence), a strict dg quotient $\cB_Y \twoheadrightarrow \cQ_Y$, a formal dg $k$-subcategory $\cE_Y \hookrightarrow \cQ_Y$ ($d|_{\cE_Y} = 0$, degrees $\{0, 1, 2\}$, also a quasi-equivalence), and strict dg $k$-functors $\cA \xrightarrow{f} \cB_Y$ and $\cE_Y \xrightarrow{r} \cA$ such that $\cA \xrightarrow{f} \cB_Y \twoheadrightarrow \cQ_Y$ agrees with $\cA \to \cE_Y \hookrightarrow \cQ_Y$ via a section of $r$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) In $\cM_Y / \cN_Y$, each cone $K_{i,p} = \cone(u_{i,p})$ becomes contractible, so every $u_{i,p} : P_{i,p} \to J_{i,p}$ turns into a homotopy equivalence. Indeed, inside the pretriangulated hull of~\cite[Theorem~3.4]{Dri04}, the ordinary mapping cone stays a cone under its standard inclusions, projections, and differential. Take any h-injective complexes $J, J' \in \cJ_Y$. Every positive-length associated graded piece of Drinfeld's filtration~\cite[(3.2)]{Dri04} contains a factor $\Hom_{\cM_Y}^\bullet(K_{i,p}, J')$, which is acyclic because $K_{i,p}$ is acyclic and $J'$ is h-injective. Over a field $k$, acyclicity survives tensor products, direct sums, and filtered colimits, so $\Hom_{\cM_Y}^\bullet(J, J') \to \Hom_{\cM_Y / \cN_Y}^\bullet(J, J')$ is a quasi-isomorphism.

Both $\cC_Y$ and $\cJ_Y$ therefore embed via quasi-equivalences into the full dg subcategory of $\cM_Y / \cN_Y$ on $\{ P_{i,p}, J_{i,p} \}$. This identifies $H^m(\cC_Y((i, p), (j, q)))$ canonically with $\Ext^m_Y(E_{i,p}|_Y, E_{j,q}|_Y)$ compatibly with global chain maps. Running the identical small Drinfeld quotient on $X$ and on $(\bP^1_k)^6$ connects $\cG_X$ by a zig-zag of quasi-equivalences to its h-injective subcategory $\cJ_X$.

(2) Cohomology of bounded locally free Hom complexes commutes with flat base change to $\overline{k}$. By Lemma~\ref{lem:koszul}, $\rho : \cH \to \cC_Y$ satisfies $H^{<0}(\cC_Y) = 0$ and induces
\[
  \rho^0 : \cH^0 \xrightarrow{\ \sim\ } H^0(\cC_Y), \qquad
  \rho^1 : \cH^1 \xrightarrow{\ \sim\ } H^1(\cC_Y), \qquad
  \rho^2 : \cH^2 \hookrightarrow H^2(\cC_Y).
\]
In particular, $\rho(\cH^0((i,p), (j,q)))$ equals $k_i \cdot \id$ when $(i, p) = (j, q)$ and $0$ otherwise. This arises directly from the $k_i$-linear endomorphisms of $E_{i,p}|_Y$. No commutation between dg quotients and scalar extension is needed. Since each $k_i / k$ is finite separable, $k_j \otimes_k k_i$ is a finite product of fields and hence semisimple. Every $(k_j, k_i)$-bimodule inclusion or surjection on $\cC_Y^m((i, p), (j, q))$ therefore splits.

To construct $\cB_Y \hookrightarrow \cC_Y$, note that bijectivity of $\rho^1 : \cH^1 \xrightarrow{\sim} Z^1(\cC_Y) / B^1(\cC_Y)$ gives $\rho(\cH^1) \cap B^1(\cC_Y) = 0$. Pick a $(k_j, k_i)$-bimodule complement $W^1$ to $B^1(\cC_Y)$ inside $\cC_Y^1$ containing $\rho(\cH^1)$, and define
\[
  \cB_Y^{<0} = 0, \qquad \cB_Y^0 = \rho(\cH^0), \qquad \cB_Y^1 = W^1, \qquad \cB_Y^{\ge 2} = \cC_Y^{\ge 2}.
\]
Then $d(\cB_Y^0) = 0$ and $d(W^1) = d(\cC_Y^1) = B^2(\cC_Y) \subseteq \cB_Y^2$. Multiplication by $\cB_Y^0$ preserves the bimodule $W^1$, while products of degree $\ge 1$ maps land in $\cC_Y^{\ge 2} = \cB_Y^{\ge 2}$. Because $Z^1(\cB_Y) = W^1 \cap Z^1(\cC_Y) = \rho(\cH^1)$, the inclusion $\cB_Y \hookrightarrow \cC_Y$ is a strict quasi-equivalence. Restricting $\rho$ to $\cA \subseteq \cH$ (which lives in degrees $\{0, 1, 2\}$) gives a strict dg functor $f : \cA \to \cB_Y$.

To build the two-degree truncation $\cB_Y \twoheadrightarrow \cQ_Y$, choose a $(k_j, k_i)$-bimodule complement $U^2$ to $Z^2(\cB_Y)$ in $\cB_Y^2$ and set
\[
  \cJ_2^{\le 1} = 0, \qquad \cJ_2^2 = U^2, \qquad \cJ_2^{\ge 3} = \cB_Y^{\ge 3}.
\]
Note that $d(U^2) \subseteq \cB_Y^3 = \cJ_2^3$, multiplication by $\cB_Y^0$ preserves $U^2$, and multiplication by $\cB_Y^{\ge 1}$ sends $\cJ_2^{\ge 2}$ into $\cB_Y^{\ge 3} = \cJ_2^{\ge 3}$. Thus $\cJ_2$ is a two-sided dg ideal of $\cB_Y$. The quotient $\cQ_Y := \cB_Y / \cJ_2$ sits in degrees $\{0, 1, 2\}$ with $\cQ_Y^0 = \rho(\cH^0)$, $\cQ_Y^1 = W^1$, $\cQ_Y^2 = Z^2(\cB_Y)$, $d(\cQ_Y^2) = 0$, $B^2(\cQ_Y) = d(W^1) = B^2(\cC_Y)$, and $H^m(\cQ_Y) = H^m(\cC_Y)$ for $m \in \{0, 1, 2\}$. For $d > 2$, $\cB_Y \twoheadrightarrow \cQ_Y$ need not be a quasi-equivalence, which neither Lemma~\ref{lem:dg-zigzag} nor Proposition~\ref{prop:split-dg} requires.

For $\cE_Y \hookrightarrow \cQ_Y$ and $r : \cE_Y \to \cA$, injectivity of $\rho^2 : \cH^2 \hookrightarrow H^2(\cQ_Y) = \cQ_Y^2 / B^2(\cQ_Y)$ implies $B^2(\cQ_Y) \cap \rho(\cH^2) = 0$. Pick a $(k_j, k_i)$-bimodule complement $V^2$ to $B^2(\cQ_Y) \oplus \rho(\cH^2)$ inside $\cQ_Y^2$, and put
\[
  \cE_Y^0 = \rho(\cH^0), \qquad \cE_Y^1 = \rho(\cH^1), \qquad \cE_Y^2 = \rho(\cH^2) \oplus V^2, \qquad \cE_Y^m = 0 \quad (m \notin \{0, 1, 2\}).
\]
Because $\rho$ is a strict dg functor and $d|_{\cH} = 0$, one has $d|_{\cE_Y} = 0$ and $\rho(\cH^1) \cdot \rho(\cH^1) \subseteq \rho(\cH^2) \subseteq \cE_Y^2$. Multiplication by $\cE_Y^0$ preserves $V^2$, and products of $V^2$ with $\cE_Y^{\ge 1}$ lie in degree $\ge 3$ and vanish in $\cQ_Y$. Since $\cQ_Y$ has cohomology only in degrees $\{0, 1, 2\}$ and $\cE_Y \hookrightarrow \cQ_Y$ induces isomorphisms on $H^0, H^1, H^2$, it is a strict quasi-equivalence.

Finally, $\cE_Y$ is the square-zero extension of $\cH / \cH^{\ge 3}$ by the degree-$2$ bimodule $V^2$, so quotienting out $V^2$ gives a strict split dg retraction $\cE_Y \twoheadrightarrow \cH / \cH^{\ge 3}$. Composing with $\cH / \cH^{\ge 3} \twoheadrightarrow \cA$ from Proposition~\ref{prop:galois-model}(4) produces $r : \cE_Y \to \cA$, whose section $\cA \to \cE_Y \hookrightarrow \cQ_Y$ equals $\cA \xrightarrow{f} \cB_Y \twoheadrightarrow \cQ_Y$.
\end{proof}

\subsection{Order-Embedded Power Set \texorpdfstring{$(\cP(\kappa), \subseteq)$}{(P(kappa), subseteq)} in a Single Fiber and Matching Upper Bound}\label{sec:maximal-fibers}

\begin{proof}[Proof of Theorems~\ref{thm:varieties} and~\ref{thm:fano}(1)]
Theorem~\ref{thm:varieties}(1) is \v{S}\v{t}ov\'{\i}\v{c}ek~\cite[Theorem~3.6(3) and Remark~(1), pp.~17--18]{Sto09}, and the existence and topological claims in Theorem~\ref{thm:varieties}(2a) are Lemma~\ref{lem:ci-exist}. Theorem~\ref{thm:varieties}(2b) and Theorem~\ref{thm:fano}(1) follow together across four cases:
\begin{itemize}
  \item $Y = X = (\bP^2_k)^3$, taking $\cB = \cH$ via Propositions~\ref{prop:galois-model} and~\ref{prop:truncation}(1).
  \item $Y = (\bP^1_k)^6$. Replace each $\bP^2$ factor in Lemma~\ref{lem:steiner} by $\bP^1 \times \bP^1$, with $x_0, x_1, x_2, x_3$ the four standard sections of $\cO(1,1)$. Form the two-term perfect complexes $Q_u = (\cO(-1,-1)^2 \xrightarrow{x_0 A + x_1 B + x_2 C_u + x_3 \cdot 0} \cO^4)$ directly in $\Perf(\bP^1 \times \bP^1)$. No hypersurface cut is taken, so fiberwise injectivity and Lemmas~\ref{lem:steiner}(3) and~\ref{lem:koszul} are not needed. Between terms of $Q_u$ and $Q_v$, every Hom sheaf is a direct sum of $\cO(1,1)$, $\cO$, and $\cO(-1,-1)$, including the degree-$-1$ sheaf $\mathcal{H}\mathit{om}(\cO^4, \cO(-1,-1)^2) \cong \cO(-1,-1)^8$. All three have zero higher cohomology, and $H^0(\bP^1 \times \bP^1, \cO(-1,-1)) = 0$. Hence $\Hom^\bullet_{\bP^1 \times \bP^1}(Q_u, Q_v)$ computes $\RHom(Q_u, Q_v)$ and sits in degrees $\{0, 1\}$. The $(D, F)$ intertwiner, K\"unneth, and Galois descent arguments of Lemma~\ref{lem:steiner}(2) and Proposition~\ref{prop:galois-model} then carry over verbatim, giving $\chi(Q_u, Q_v) = 4 + 16 - 2 \cdot 4 \cdot 4 = -12$ and $\dim \Ext^1(Q_u, Q_v) = 12 + \delta_{u,v} \ge 12$.
  \item Any smooth ample hypersurface $Y \subset (\bP^2_k)^3$ ($d = 5$) or smooth complete intersection $Y \subset (\bP^2_k)^3$ of dimension $2 \le d \le 4$ with cutting multidegrees $\ge (2, 2, 2)$, taking $\cB = \cB_Y$ from Proposition~\ref{prop:truncation}.
  \item Any product $Y' = Y \times_k Z$ with a smooth projective $k$-variety $Z$ satisfying $\bR\Gamma(Z, \cO_Z) \simeq k$, taking $Z = \Spec k$ when no extra factor is present and using $p_1^* : \Dqc(Y) \to \Dqc(Y')$ from Corollary~\ref{cor:ascent}(3).
\end{itemize}

Set $\cT = \Dqc(Y')$. Proposition~\ref{prop:truncation}(1) and Corollary~\ref{cor:ascent}(2)--(3) furnish an exact, fully faithful, coproduct-preserving functor
\[
  I_{\cB} : D(\cB) \longrightarrow \cT
\]
sending representables of $D(\cB)$ into $\cT^c = \Perf(Y')$, with exact coproduct-preserving right adjoint $R_{\cB} : \cT \to D(\cB)$ satisfying $R_{\cB} \circ I_{\cB} \simeq \id_{D(\cB)}$. Lemma~\ref{lem:dg-zigzag}, Proposition~\ref{prop:split-dg}, and Proposition~\ref{prop:truncation}(2) also produce a dg functor $f : \cA \to \cB$ and an exact, coproduct-preserving, compact-preserving left inverse $G : D(\cB) \to D(\cA)$ to $f_*$, where $\cA = \bigsqcup_{i \in I} \cA_i$, $|I| = \kappa$, and $D(\cA_i) \simeq D(k_i P)$.

First embed $(\cP(\kappa), \subseteq)$ into a single compact-object fiber. For each $i \in I$, Theorem~\ref{thm:posets}(2) over $k_i$ gives a non-compactly-generated smashing localizing subcategory $\cK_i \subseteq D(\cA_i)$. Put $\cK_i^{\mathrm{cgen}} := \Loc_{D(\cA_i)}(\cK_i \cap D(\cA_i)^c)$ and pick $C_i \in \cK_i \setminus \cK_i^{\mathrm{cgen}}$. Supported on component $i$, $\cK_i$ is smashing in $D(\cA) = \prod_{j \in I} D(\cA_j)$. Set
\[
  \cL_i := \Loc_{\cT}\bigl(I_{\cB}(f_*(\cK_i))\bigr) \subseteq \cT.
\]
By Propositions~\ref{prop:split-dg}(1) and~\ref{prop:full-embed}(1), each $\cL_i$ is smashing in $\cT$, lies in $\EssIm(I_{\cB})$, and is generated by a small set $\cW_i \subseteq \cL_i$ (Lemma~\ref{lem:set-gen}). Put
\[
  \cL := \bigvee_{i \in I} \cL_i = \Loc_{\cT}\!\left(\bigcup_{i \in I} \cW_i\right),
  \qquad
  \cM := \Loc_{\cT}(\cL \cap \cT^c),
\]
and for each subset $J \subseteq I$ define
\[
  \cL(J) := \cM \vee \bigvee_{i \in J} \cL_i = \Loc_{\cT}\!\left((\cL \cap \cT^c) \cup \bigcup_{i \in J} \cW_i\right).
\]
Check three properties of $\{ \cL(J) \}_{J \subseteq I}$:
\begin{enumerate}
  \item Every $\cL(J)$ is smashing. Since $\cT^c$ is essentially small, $\cL(J)$ is generated by a small set and admits a Bousfield localization functor~\cite[Proposition~5.2.1(1), \S6.3, and Theorem~7.2.1(2)]{Kra10}. Its orthogonal $\cL(J)^\perp = \cM^\perp \cap \bigcap_{i \in J} \cL_i^\perp$ is closed under small coproducts, because $\cM$ is compactly generated (hence smashing~\cite[p.~194]{Kel94}) and each $\cL_i$ is smashing. Thus $\cL(J)$ is smashing~\cite[Proposition~5.5.1]{Kra10}.
  \item Every $\cL(J)$ has the same compact intersection $\cC_0 := \cL \cap \cT^c$. Indeed, $\cM \subseteq \cL(J) \subseteq \cL$ forces $\cL \cap \cT^c \subseteq \cM \cap \cT^c \subseteq \cL(J) \cap \cT^c \subseteq \cL \cap \cT^c$.
  \item Inclusion obeys $\cL(J) \subseteq \cL(J') \iff J \subseteq J'$. The reverse implication is clear. For the forward implication, $\EssIm(I_{\cB})$ is localizing and contains each $\cL_i$, so $\cM \subseteq \cL \subseteq \EssIm(I_{\cB})$. For each $i \in I$, define the exact coproduct-preserving functor
  \[
    F_i := \pr_i \circ G \circ R_{\cB}|_{\EssIm(I_{\cB})} : \EssIm(I_{\cB}) \longrightarrow D(\cA_i),
  \]
  where $\pr_i : D(\cA) \to D(\cA_i)$ projects onto component $i$. For any $C \in \cL \cap \cT^c$, since $C \in \EssIm(I_{\cB})$, Proposition~\ref{prop:full-embed}(1) gives $R_{\cB}(C) \in D(\cB)^c$. Since $G$ and $\pr_i$ preserve compacts, $F_i(C) \in D(\cA_i)^c$.

  On the generators $I_{\cB}(f_*(W))$ ($W \in \cK_j$) of $\cL_j$,
  \[
    F_i(I_{\cB}(f_*(W))) \cong \pr_i(G(f_*(W))) \cong \pr_i(W) =
    \begin{cases}
      W \in \cK_i & \text{if } j = i, \\
      0 & \text{if } j \neq i.
    \end{cases}
  \]
  Exactness and coproduct-preservation of $F_i$ kill $F_i(\cL_j)$ for $j \neq i$ and send $\cL_i$ into $\cK_i$. Hence $F_i(\cL) \subseteq \cK_i$. Because $F_i$ carries compact objects to compact objects, $F_i(\cL \cap \cT^c) \subseteq \cK_i \cap D(\cA_i)^c$, which implies
  \[
    F_i(\cM) = F_i(\Loc_{\cT}(\cL \cap \cT^c)) \subseteq \Loc_{D(\cA_i)}(\cK_i \cap D(\cA_i)^c) = \cK_i^{\mathrm{cgen}}.
  \]
  Whenever $i \notin J'$, every generator of $\cL(J')$ therefore maps into $\cK_i^{\mathrm{cgen}}$, so $F_i(\cL(J')) \subseteq \cK_i^{\mathrm{cgen}}$. If instead $i \in J$, the element $I_{\cB}(f_*(C_i)) \in \cL_i \subseteq \cL(J)$ satisfies $F_i(I_{\cB}(f_*(C_i))) \cong C_i \notin \cK_i^{\mathrm{cgen}}$. An inclusion $\cL(J) \subseteq \cL(J')$ forces $J \subseteq J'$. Every nonempty $J \subseteq I$ ($2^\kappa$ sets in total) obeys $\cL(J) \supsetneq \cL(\emptyset) = \cM = \Loc_{\cT}(\cL(J) \cap \cT^c)$ and thus violates the unrestricted telescope conjecture.
\end{enumerate}

To match this with an upper bound of $2^\kappa$, invoke Krause's bijection~\cite[Corollary~12.5]{Kra05} between smashing subcategories of $\cT = \Dqc(Y')$ and exact ideals of morphisms inside a skeleton of $\cT^c = \Perf(Y')$. Pick an ample line bundle $\cO_{Y'}(1)$ on the smooth projective $k$-variety $Y'$; the countable set $\{ \cO_{Y'}(n) : n \in \bZ \}$ thickly generates $\Perf(Y')$ (a single compact generator also exists~\cite[Theorem~3.1.1]{BV03}). Properness makes every $\Hom_{\Dqc(Y')}(A, B)$ between perfect complexes finite-dimensional over $k$, hence of size at most $\kappa$.

Generate $\Perf(Y')$ in $\aleph_0$ inductive steps by closing this countable family under shifts, finite direct sums, mapping cones, and direct summands cut out by idempotents, which split uniquely up to isomorphism in $\Perf(Y')$. At each stage, at most $\kappa$ isomorphism classes of objects and at most $\kappa$ morphisms appear. A skeleton of $\Perf(Y')$ thus holds at most $\kappa$ morphisms in total; it admits at most $2^\kappa$ morphism ideals and therefore at most $2^\kappa$ smashing subcategories of $\Dqc(Y')$. Together with the $2^\kappa$ lower bound inside a single fiber, the exact count is $2^\kappa$.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:varieties}--\ref{thm:posets} establish the $1 \mid 2$ homological threshold for the unrestricted (non-tensor-ideal) telescope conjecture across smooth projective varieties, torsion-free word-hyperbolic group algebras, and finite poset incidence algebras over every field $k$. On affine noetherian schemes, $\cO_X$ generates $\Dqc(X)$ and every smashing subcategory is automatically a tensor ideal~\cite{Nee92,AJS04,BF11}. Once the tensor-ideal condition is removed on a smooth projective surface, there already exist $2^\kappa$ non-compactly-generated smashing subcategories with the exact same perfect complexes. On the geometric side, minimal rational surfaces with full strong exceptional collections remain open:

\needspace{5\baselineskip}
\begin{openquestion}[The projective plane and low-Picard-rank del Pezzo surfaces]\label{oq:p2}
Does the unrestricted telescope conjecture fail for $\Dqc(\bP^2_k)$ itself, or more generally for every smooth projective surface over $k$ whose derived category admits a full strong exceptional collection? Theorem~\ref{thm:varieties} resolves smooth complete-intersection surfaces in $(\bP^2_k)^3$ of cutting multidegrees $\ge (2,2,2)$ (which have ample canonical bundle), and Theorem~\ref{thm:fano}(1) resolves the split toric Fano sixfolds $(\bP^2_k)^3$ and $(\bP^1_k)^6$, while $\bP^2_k$ and low-Picard-rank del Pezzo surfaces remain open.
\end{openquestion}

On the algebraic and combinatorial side, the explicit $C'(1/6)$ triangulation $\Sigma \simeq BG$ produces a large vertex count $|V(\Sigma)|$ (on the order of $10^7$), leaving open how small a finite witness can be:

\needspace{5\baselineskip}
\begin{openquestion}[Minimal poset size and smallest-rank hyperbolic witnesses]\label{oq:poset}
What is the minimum cardinality $|P|$ of a finite poset of global dimension $2$ whose incidence algebra $kP$ violates the telescope conjecture, and what is the minimum integer $N$ for which the Boolean lattice algebra $(kA_2)^{\otimes N}$ fails? Likewise, does failure hold for $D(kG)$ of every torsion-free word-hyperbolic group $G$ admitting an acyclic normal subgroup $N \triangleleft G$ with $G/N \cong \bZ$?
\end{openquestion}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

{\raggedright

}

\end{document}